\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{booktabs,tabularx}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claimed}[theorem]{Claimed result}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{evidence}[theorem]{Computational evidence}

\newcommand{\F}{\mathbb F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\pit}{\tilde\pi}
\newcommand{\Ap}{A_{+}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\dlog}{\operatorname{dlog}}
\newcommand{\ev}{\operatorname{ev}}

\title[Thakur's conjectures in function field arithmetic]{Thakur's Conjectures in Function Field Arithmetic: A Report On Queries to Frontier Agents}
\date{23 October 2026 (created); 27 October 2026 (revised)}

\begin{document}

\begin{abstract}
This report was created on 23 October 2026 from six AI research reports
generated with the \texttt{frontier-dump} skill on Dinesh Thakur's
conjectures in function field arithmetic. Taylor Dupuy initiated those
queries during his talk \emph{How to Use AI in Mathematical Research
Effectively} at the University of Rochester Number Theory Seminar on
that date. The six reports were synthesized with \texttt{harvest-dumps}
and developed into this manuscript with \texttt{using-latexpowers}.

We survey the current status of several conjectures of Dinesh Thakur and
his coauthors on the arithmetic of $\Fq[t]$: the degree hypotheses for
power sums, the characterisation of zeta-like multizeta values in genus
zero and in higher genus, the relations among multizeta values, the
distribution of zeros of Goss zeta functions, and the automata-theoretic
transcendence questions for special values.  For each conjecture we give
the precise statement and its status in the literature.

The six computational research dumps report several results and
refutations.  Among them, the recursion predicted by Thakur's second
power-sum hypothesis fails for
an explicit family of exponents at thirteen non-prime values of $q$
(a computer-assisted result); the
shuffle relations, even with Frobenius and Carlitz's Eulerian evaluations,
do not generate all relations among multizeta values; a closed formula
for a $v$-adic valuation difference conjectured by Thakur holds only after
a sign change (and, for $d\ge4$, halving), and the corrected formula is proved, with
computer assistance, for degrees $d\le 11$; and the $v$-adic Newton
polygon of a Goss zeta function over $\F_2[t]$ at a prime of degree two
has a slope of multiplicity one, which appears to contradict a result
claimed in a 2023 preprint (this conflict needs human verification).  The
shuffle result and an assembly of published theorems describing all
relations are elementary, and we claim no novelty for them.  We also write out a
proof of a theorem of Wen and Yao on $v$-adic arithmetic gamma values.
Computational evidence is labelled as such throughout, and the open
problems are listed.

This manuscript is AI-generated by Claude Code
(model \texttt{claude-opus-5-5}) from AI-generated research dumps; its
proofs received only AI review, and no human has checked them.
\end{abstract}

\maketitle
\begin{center}
\textbf{AI Generated}\qquad\textbf{PRINTED BY: Taylor Dupuy}
\end{center}

\tableofcontents

\section{Introduction}\label{sec:intro}

Thakur's work on $A=\Fq[t]$ has produced a large and precise set of
conjectures, many of them found by computation: on the degrees of power
sums of monic polynomials, on which multizeta values are rational
multiples of a single zeta value, on the relations among multizeta values,
on the valuations of $v$-adic power sums and hence the zeros of Goss's
$v$-adic zeta functions, and on the algebraicity of special values via
automata.  Some of these conjectures have since been proved, some only in
part, and some have turned out to be false.  This paper records their status
as of October 2026 and adds new partial results, corrections and
counterexamples.

A single example shows how prime-field intuition can fail.  For $q$ prime,
Thakur proved that the degrees $s_d(k)=-\deg\sum_{a}a^{-k}$ (sum over monic
$a$ of degree $d$) satisfy the recursion
$s_d(k)=s_{d-1}(s_1(k))+s_1(k)$.  For $q=4$ and $k=75$ one computes
$s_1(75)=96$ and $s_1(96)=384$, so the recursion predicts $s_2(75)=480$,
while in fact $s_2(75)=348$ (Example~\ref{ex:q4k75}; this example is
Thakur's).  Section~\ref{sec:powersums} shows that the failure is
systematic.

\subsection*{Audience and conventions}
We write for readers who know the Carlitz module, its period $\pit$, the
Carlitz zeta values, Thakur's multizeta values and Goss's zeta functions.
We recall definitions and fix notation in Section~\ref{sec:notation}, but
we do not develop the theory.  Every statement carries one of the following
statuses.
\begin{itemize}
\item \emph{Imported} results are cited at the head of the statement.  When
  we did not read the cited passage ourselves, we say how it was seen
  (abstract only, or as reported by another source).
\item Results announced in \emph{unrefereed preprints} are stated as
  \emph{claimed results} or in prose, never as theorems.  This applies to
  \cite{ChenOno2026}, \cite{Hu26}, \cite{KMU23}, \cite{CWY24} and
  \cite{DVPC14}.
\item Results \emph{proved here} have complete proofs in this paper.  Some
  are new, some are elementary assemblies of published theorems, and some
  write out arguments that the literature omits; we say which.
\item \emph{Computer-assisted} results are finite statements certified by an
  exact computation, and the certificate is described.
\item \emph{Computational evidence} (the environment of that name) records
  finite numerical observations.  It never establishes the general claim.
\item \emph{Conjectures} are attributed.  New conjectures are marked as
  such.
\end{itemize}
Results from the six AI-generated research records that this paper
harvests are cited as \cite{DataPS,DataZL,DataHG,DataMZ,DataGZ,DataAT};
certificates name the scripts and data files there.  Each section begins
with the refutations and corrections it contains and then turns to
positive results.  Diophantine approximation exponents and
continued fractions are outside the scope of this paper.

\subsection*{Summary}
Table~\ref{tab:status} summarises the status of each conjecture.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}p{3.3cm}Xp{4.2cm}@{}}
\toprule
Conjecture & Status in the literature & New here\\
\midrule
H1, H2 (power sums) \cite{Thakur2009PowerSums}
& Recursion for $q$ prime: \cite{Thakur2009PowerSums}; H1, H2 for $q=p$
  claimed in the preprint \cite{ChenOno2026}
& The H2 recursion fails at $13$ non-prime $q$ (Thm.~\ref{thm:H2-fails});
  H1 open (evidence only)\\
Zeta-like MZVs, $\Fq[t]$ \cite{LRT14}
& Weight $\le q^2$ settled \cite{LeNgoDac22}; families proved \cite{Chen17};
  tails Eulerian \cite{CPY19}
& Props.~\ref{prop:zl-depth2-min}, \ref{prop:zl-weight-bound}; completeness
  above $q^2$ open\\
Zeta-like, higher genus \cite{LRT20}
& Both numbered conjectures proved \cite{CNP23}
& Erratum in a display of \cite{CNP23} (Rem.~\ref{rem:rteg2})\\
All MZV relations
& Todd's conjecture: $B^*$ form proved \cite{CCM23}; $B$ form claimed in
  the preprint \cite{Hu26}
& Shuffle-type relations do not suffice (Thm.~\ref{thm:not-shuffle},
  elementary)\\
Goss zeros, $v$-adic \cite{Thakur2013Vadic}
& Ordinary curves: claimed in the preprint \cite{KMU23}
& Lemmas \ref{lem:LB}, \ref{lem:L}; Thakur's formulas proved for $d\le 11$
  with one correction (Thm.~\ref{thm:thakur-vadic}); apparent conflict with
  \cite[Thm.~1.10]{KMU23}\\
Automata, $v$-adic $\Gamma$ \cite{WenYao02}
& Open beyond $\deg v=1$ and residue $0$; rational arguments claimed in
  the preprint \cite{CWY24}
& Proof of \cite[Thm.~8]{WenYao02} written out (Thm.~\ref{thm:wen-yao-A})\\
\bottomrule
\end{tabularx}
\caption{Status of the conjectures discussed in this paper.}
\label{tab:status}
\end{table}

\section{Notation and standing facts}\label{sec:notation}

Throughout, $q=p^f$ is a power of the prime $p$, $A=\Fq[t]$, $K=\Fq(t)$,
and $K_\infty=\Fq((1/t))$ is the completion at the infinite place, with
completed algebraic closure $\C_\infty$.  We write $\Ap$ for the monic
elements of $A$ and $A_{+,d}$ for those of degree $d$.  Put
$[n]=t^{q^n}-t$, $D_n=\prod_{i=1}^{n}[i]^{q^{n-i}}$ (so $D_0=1$ and $D_n$
is the product of the elements of $A_{+,n}$), and
$\ell_n=\prod_{i=1}^{n}(t-t^{q^i})$.  A finite place is a monic irreducible
$v\in A$; we write $D=\deg v$ and reserve $d$ for the degree of summation
in power sums.  $K_v$ is the completion of $K$ at $v$, and
$\val_v$ its normalised valuation.

\begin{definition}\label{def:powersums}
Let $k\in\Z$ and $d\ge0$.
\begin{enumerate}
\item The \emph{power sum} is $S_d(k)=\sum_{a\in A_{+,d}}a^{-k}\in K$, and
  $s_d(k)=-\deg S_d(k)=\val_\infty S_d(k)$.
\item For a finite place $v$, the \emph{$v$-adic power sum} is
  $S_{d,v}(k)=\sum_{a\in A_{+,d},\,v\nmid a}a^{-k}\in K$, and
  $v_d(k)=\val_v S_{d,v}(k)$ (with $v_d(k)=\infty$ if $S_{d,v}(k)=0$).
\end{enumerate}
\end{definition}

This is the notation of \cite{Thakur2009PowerSums,Thakur2013Vadic}; note
that $S_d(k)$ has exponent $-k$.

\begin{definition}\label{def:mzv}
Let $\mathfrak s=(s_1,\dots,s_r)$ be a tuple of positive integers.
\begin{enumerate}
\item The \emph{weight} of $\mathfrak s$ is $w(\mathfrak s)=s_1+\dots+s_r$
  and its \emph{depth} is $r$.
\item Thakur's \emph{multizeta value} is
  $\zeta(\mathfrak s)=\sum_{d_1>d_2>\dots>d_r\ge0}
  S_{d_1}(s_1)\cdots S_{d_r}(s_r)\in K_\infty$.
\item $\zeta(\mathfrak s)$ (or $\mathfrak s$) is \emph{zeta-like} if
  $\zeta(\mathfrak s)/\zeta(w(\mathfrak s))\in K$.
\item $\zeta(\mathfrak s)$ is \emph{Eulerian} if
  $\zeta(\mathfrak s)/\pit^{\,w(\mathfrak s)}\in K$.
\end{enumerate}
\end{definition}

Sections~\ref{sec:highergenus} and~\ref{sec:goss} also use a more general
base ring.

\begin{definition}\label{def:general-A}
Let $X$ be a smooth, projective, geometrically irreducible curve over
$\Fq$ of genus $g$, and let $\infty$ be a closed point of $X$ of degree
$d_\infty$.
\begin{enumerate}
\item The \emph{base ring} is the ring $A$ of functions on $X$ regular away
  from $\infty$.  Its fraction field is $K$, and $K_\infty$ is the
  completion at $\infty$.
\item The \emph{class number} of $A$ is the order of its ideal class
  group, and $H\subset K_\infty$ is the Hilbert class field of $A$ in the
  sense of \cite{CNP23} (the maximal unramified abelian extension of $K$
  in which $\infty$ splits completely).
\item Suppose $d_\infty=1$.  Fix a uniformiser of $K_\infty$ and the sign
  function $\operatorname{sgn}\colon K_\infty^\times\to\Fq^\times$ it
  determines \cite[\S1.2]{CNP23}.  An element $a\in A$ is \emph{monic} if
  $\operatorname{sgn}(a)=1$, and $A_{+,d}$ is the set of monic $a$ with
  $\deg a=-\val_\infty(a)=d$.  The power sums $S_d(k)$ and the multizeta
  values $\zeta_A(\mathfrak s)$ are defined by the formulas of
  Definitions~\ref{def:powersums} and~\ref{def:mzv} with these $A_{+,d}$,
  and $\zeta_A(\mathfrak s)$ is \emph{zeta-like} if
  $\zeta_A(\mathfrak s)/\zeta_A(w(\mathfrak s))\in K$.
\item With $d_\infty=1$, let $\pit_A$ be the period of the standard
  sign-normalised rank-one Drinfeld module attached to $A$.  Following
  \cite{LRT20} and \cite{CNP23}, $\zeta_A(\mathfrak s)$ is \emph{Eulerian}
  if $\zeta_A(\mathfrak s)/\pit_A^{\,w(\mathfrak s)}$ is algebraic over $K$.
\item The \emph{$p$-rank} of $X$ is the $\F_p$-dimension of the $p$-torsion
  of its Jacobian over $\overline{\F}_q$.  $X$ is \emph{ordinary} if its
  $p$-rank equals $g$; an elliptic curve is \emph{supersingular} if its
  $p$-rank is $0$.
\end{enumerate}
\end{definition}

For $A=\Fq[t]$ the Carlitz module is the sign-normalised module, and the
two notions of Eulerian in Definitions~\ref{def:mzv}
and~\ref{def:general-A} agree: by Chang's Euler dichotomy
\cite[Cor.~2.3.3]{Chang14}, a multizeta value $Z$ of weight $w$ either has
$Z/\pit^{\,w}\in K$ or is algebraically independent from $\pit$.
When $A$ has class number one,
$H=K$.  Lara Rodr\'iguez and Thakur state that,
apart from the rings $\Fq[t]$, exactly four base rings with $d_\infty=1$
have class number one \cite[\S3]{LRT20}:\footnote{Kramer-Miller and Upton
\cite[\S1.1]{KMU23} speak of ``exactly eight such $A$ in all
characteristics''; we did not reconcile the two counts, which may use
different conventions for $\infty$.}
\begin{enumerate}
\item[(i)] $\F_2[x,y]/(y^2+y=x^3+x+1)$;
\item[(ii)] $\F_3[x,y]/(y^2=x^3-x-1)$;
\item[(iii)] $\F_4[x,y]/(y^2+y=x^3+w)$, where $w^2+w+1=0$;
\item[(iv)] $\F_2[x,y]/(y^2+y=x^5+x^3+1)$.
\end{enumerate}
In each case $\infty$ is the unique point at infinity of the affine model.
These are the curves used in the computations of
Section~\ref{sec:goss}.
The first three curves have genus $1$ and the last has genus $2$.  The
three elliptic curves are supersingular (in characteristic $2$ the
Weierstrass equation has $a_1=0$, and in characteristic $3$ it has
$a_2=0$), and the genus-$2$ curve (iv), an Artin--Schreier curve
$y^2+y=f(x)$, has $p$-rank $0$.  We refer to these
rings as (i)--(iv) throughout.

We use two standard facts without further comment.  Every
$\zeta(\mathfrak s)$ is nonzero \cite{Thakur2009Relations}.  By Carlitz,
$\zeta(n)/\pit^{\,n}\in K$ when $(q-1)\mid n$
\cite[\S5]{Thakur2004Book}, and by Yu's theorem it is transcendental
otherwise \cite{Yu91}.  Hence a zeta-like value of weight divisible
by $q-1$ is Eulerian.  Conversely, an Eulerian value is zeta-like, and its
weight is divisible by $q-1$, because $\pit^{\,n}\in K_\infty$ only when
$(q-1)\mid n$.

\section{Power sums: Thakur's hypotheses H1 and H2}\label{sec:powersums}

\subsection{Statements}
For $k\ge0$ and $d\ge0$, Carlitz's generating-function theorem
\cite[2.3]{Thakur2009PowerSums} expresses $S_d(k+1)$ as a finite sum over
decompositions $k=\sum_{i=0}^{d}k_iq^i$ with $k_i\ge0$.  By Lucas's
theorem only decompositions in which the $k_i$ add without carry in base
$p$ contribute.  The term of such a decomposition has degree
$b(0,d)+\sum_i k_i\,b(i,d)$, where
\begin{equation}\label{eq:bid}
 b(i,d)=-\Bigl[\frac{q^{d+1}-q^{i+1}}{q-1}+iq^i\Bigr]
 \qquad(0\le i\le d),
\end{equation}
as in \cite[2.3.1(4)]{Thakur2009PowerSums}.

\begin{remark}\label{rem:bid-sign}
In a plain-text extraction of \cite[(4)]{ChenOno2026} the term $iq^i$
appears outside the bracket, which one might take as an alternative
convention.  In fact the bracketed form \eqref{eq:bid} is the one that
matches the exact degrees in Section~\ref{sec:ps-results}; the
discrepancy may be an extraction artefact, and the typeset preprint was
not checked.
\end{remark}

\begin{conjecture}[Hypothesis H1, {\cite[2.3.1]{Thakur2009PowerSums}}]\label{conj:H1}
For every $q$, $d$ and $k$, among the carry-free decompositions of $k$ in
Carlitz's formula for $S_d(k+1)$ there is exactly one whose term has
maximal degree.
\end{conjecture}

Under H1, $s_d(k+1)=-(b(0,d)+\sum k_ib(i,d))$ for the maximising
decomposition.  The second hypothesis comes from the expansion
$S_{d}(k)=-\sum_{j\ge1,\,(q-1)\mid j}\binom{-k}{j}t^{-(k+j)}S_{d-1}(k+j)$
\cite[3.2]{Thakur2009PowerSums}.

\begin{conjecture}[Hypothesis H2, {\cite[3.2]{Thakur2009PowerSums}}]\label{conj:H2}
Let $q$ be prime and $k,d\ge1$.  Then the minimum of
$s_{d-1}(s_1(k)+j)+s_1(k)+j$ over $j\ge0$ with $(q-1)\mid j$ and
$\binom{s_1(k)+j-1}{k-1}\not\equiv0\pmod p$ is attained exactly once, at
$j=0$.  Consequently
\begin{equation}\label{eq:recursion}
 s_d(k)=s_{d-1}(s_1(k))+s_1(k).
\end{equation}
\end{conjecture}

\begin{theorem}[{\cite[Thm.~1]{Thakur2009PowerSums}}]\label{thm:thakur-recursion}
If $q$ is prime, then \eqref{eq:recursion} holds for all $k\in\Z$ and
$d\ge1$.
\end{theorem}

Thakur also states a third hypothesis.

\begin{conjecture}[Hypothesis H3, {\cite[A.10]{Thakur2009PowerSums}}]\label{conj:H3}
For every $q$, $d\ge1$ and $k\ge1$ with $p\nmid k$, $s_d(k)<s_d(k+1)$.
\end{conjecture}
  The preprint
\cite{ChenOno2026} announces proofs of H1 and H2 for $q=p$ and of H3 for
all $q$, with Lean formalisations generated by an automated prover.  We
have not checked these proofs, and the preprint is unrefereed.  For
non-prime $q$, H2 was not conjectured, and H1 is open.

\subsection{The recursion fails for non-prime \texorpdfstring{$q$}{q}}\label{sec:ps-results}

It is natural to expect that, apart from the location of the minimum, H2
and the recursion \eqref{eq:recursion} survive for $q=p^f$ with $f\ge2$.
In fact they fail for an explicit family of exponents.

\begin{theorem}[computer-assisted]\label{thm:H2-fails}
Let $q=p^f$ be one of $4$, $8$, $16$, $32$, $64$, $9$, $27$, $81$, $25$,
$125$, $49$, $121$, $169$, and put $k=q^3+pq+p^2-1$.  Then
\[
 s_2(k)\ne s_1(s_1(k))+s_1(k).
\]
Moreover, $j=q(q-1)$ is admissible in the minimisation of
Conjecture~\ref{conj:H2} with $d=2$, and its value
$s_1(s_1(k)+j)+s_1(k)+j$ equals $s_2(k)$.  For $q\in\{4,8,9,16,25,27\}$,
$j=q(q-1)$ is the unique minimiser.
\end{theorem}

\begin{proof}[Certificate]
For each listed $q$, an exact dynamic program over carry-free
decompositions finds the maximal degree in Carlitz's formula for
$S_2(k)$.  It finds that the maximum is attained by a single decomposition
whose coefficient is nonzero modulo $p$.  Since Carlitz's formula is an
identity, $s_2(k)$ is then minus that degree.  The value $s_1(m)=m+j$,
with $j$ the least positive multiple of $q-1$ such that
$\binom{-m}{j}\not\equiv0\pmod p$ \cite[3.1]{Thakur2009PowerSums}, gives
the right-hand side and the value at $j=q(q-1)$
(\cite{DataPS}, \texttt{scripts/family.py}, \texttt{family\_check.json}).
For the uniqueness statement, a minimiser enumerates the admissible $j$
until the lower bound $s_1(s_1(k)+j)+s_1(k)+j\ge2(s_1(k)+j)$ exceeds the
best value found, so its list of minimisers is complete
(\cite{DataPS}, \texttt{scripts/powersums.py}, function \texttt{h2}; run
for these six $q$ in \cite{Checks}, \texttt{h2\_family\_uniqueness.out}).
For $q=4$ the three degrees were also recomputed by an independent direct
summation (Example~\ref{ex:q4k75}; \cite{Checks},
\texttt{independent\_check.py}).
\end{proof}

\begin{example}\label{ex:q4k75}
Let $q=4$ and $k=75=4^3+2\cdot4+2^2-1$.  Direct summation of the $16$
terms $a^{-75}$, $a\in A_{+,2}$, in $\F_4((1/t))$, together with the
analogous sums for $d=1$, gives
\[
 s_1(75)=96,\qquad s_1(96)=384,\qquad s_2(75)=348\ne 480=s_1(96)+s_1(75).
\]
The minimum in Conjecture~\ref{conj:H2} is at $j=12=q(q-1)$, as Thakur
already observed \cite[A.11]{Thakur2009PowerSums}.
\end{example}

\begin{remark}\label{rem:thakur-nonprime}
Thakur already gave further non-prime counterexamples
\cite[A.9, A.11]{Thakur2009PowerSums}, which we record without
re-verification.  For $q=4$ and $d=2$, among the arguments $k=-m$ with
$m$ odd and $m\le1000$ (that is, for the power sums
$S_2(-m)=\sum_{a\in A_{+,2}}a^{m}$), the recursion \eqref{eq:recursion}
fails exactly for $m=181,437,565,661,693,709,721,949$.  A naive generalisation to $q=p^f$ of
the prime-field formula for $s_d(k+1)$ fails already for $d=1$ at
$k+1=11$, where it gives $44$ and $220$ for $d=1,2$; the true value
$s_1(11)=32$ was re-verified.  And without the binomial condition the
minimum in Conjecture~\ref{conj:H2} need not be at $j=0$ even for prime
$q$ (take $q=d=2$, $k=4$).  Two further expectations fail in Thakur's
examples.  The inequality $s_d(k)<s_d(k+q-1)+q-1$, which would give
uniqueness of the minimum and strict growth in $d$, fails for $q=2$,
$d=2$, $k=2^d$ \cite[A.9]{Thakur2009PowerSums}.  And for non-prime $q$
the two summands $u,v$ that compute $s_d(k+1)$ in the prime case need not
be sub-sums of the base-$p$ expansion of $k$; Thakur lists $k+1=11$, $43$,
$47$, $59$, $75$, $107$, $139$ and their $2$-power multiples for $q=4$
\cite[A.11]{Thakur2009PowerSums}.
\end{remark}

\begin{remark}\label{rem:h2-prime}
For $q=p\in\{3,5,7,11\}$ and the same $k$, the binomial condition in
Conjecture~\ref{conj:H2} excludes $j=q(q-1)$, and the recursion holds, as
Theorem~\ref{thm:thakur-recursion} requires.  We have not proved that the
family fails for every non-prime $q$.  In every range swept, the smallest
$k$ violating the recursion for $q=4,8,9,16,25,27$ was the family member
$q^3+pq+p^2-1$.
\end{remark}

Since H2 is stated only for prime $q$, its literal extension is false, but
uniqueness of the minimum may survive.  We record this as a new conjecture.

\begin{conjecture}[new; Hypothesis H2$^*$]\label{conj:H2star}
For every $q$ and $k,d\ge1$, the minimum in Conjecture~\ref{conj:H2} is
attained exactly once.
\end{conjecture}

If H2$^*$ holds, then $s_d(k)=\min_j\bigl[s_{d-1}(s_1(k)+j)+s_1(k)+j\bigr]$,
because the expansion of $S_d(k)$ in terms of the $S_{d-1}(s_1(k)+j)$ then
has a unique term of least valuation.

\begin{evidence}\label{ev:H2star}
Failures of \eqref{eq:recursion} occurred for every non-prime $q$ tested.
There were $34,27,6$ failures for $q=4$ at $d=2,3,4$; $35,10$ for $q=8$ at
$d=2,3$; $35$ for $q=9$ at $d=2$; and $68,76,90$ for $q=16,25,27$ near
$k\approx q^3$.  In all about $1.1\times10^4$ cases examined the minimum
was unique and equal to the exact $s_d(k)$.  Prime controls showed no
failures.  The family members of Theorem~\ref{thm:H2-fails} with
$q\in\{32,49,64,81,121,125,169\}$ lie outside the sweeps.
\end{evidence}

\subsection{Hypothesis H1 for non-prime \texorpdfstring{$q$}{q}}

It is natural to expect that extension-field effects, such as
cancellation among equal-degree terms, break H1 when $f\ge2$.  The
computations found no failure.

\begin{evidence}\label{ev:H1}
H1 held in about $1.07\times10^5$ non-prime cases: $q=4$ ($d\le8$,
$k\le4000$), $q=8,9$ ($d\le6$, $k\le4000$), $q=16,25$ ($d\le4$, $k\le3000$),
and $2790$ further cases near $k\approx q^3$ for $q=16,25,27$.  It also held
in about $1.1\times10^5$ prime-field control cases.  The exact degrees were
validated against direct summation in $500$ cases ($q=3,4,5,8,9,25$) with no
mismatch.
\end{evidence}

\begin{remark}\label{rem:A8tie}
Thakur exhibits two carry-free decompositions of $k=2q^6+2q^3$ with equal
contributions \cite[A.8]{Thakur2009PowerSums}, which might suggest a
failure of H1.  In the computations this tie never occurred at the maximum
($q=3,4,5,7,8,9,16,25$; $d=6,7$), so it is not a counterexample.
\end{remark}

\begin{remark}\label{rem:H1-obstruction}
For $q=p$, one unit $p^e$ placed in slot $i$ of a decomposition lands at
position $e+i$ of $k$, the per-unit costs
$\gamma_i=(q^{d+1-i}-q)/(q-1)+i$ decrease strictly in $i$, and the
greedy-plus-exchange argument claimed in the preprint \cite{ChenOno2026}
is said to give uniqueness.  For
$f>1$ the unit lands at position $e+fi$, each base-$p$ digit holds at most
$p-1$ units, and positions $f$ apart are coupled.  Equal-cost exchanges
therefore exist (the tie of Remark~\ref{rem:A8tie} is one).  A proof of H1
for $q=p^f$ must show that no equal-cost exchange is available at the
optimum.
\end{remark}

\section{Zeta-like multizeta values over \texorpdfstring{$\Fq[t]$}{Fq[t]}}\label{sec:zetalike}

\subsection{The conjectures}
Since $\zeta(p\mathfrak s)=\zeta(\mathfrak s)^p$, one restricts to
\emph{primitive} tuples, those $\mathfrak s$ whose entries are not all
divisible by $p$ \cite[\S2]{LRT14}.  Lara Rodr\'iguez and Thakur
\cite{LRT14} conjectured a description of zeta-like tuples of depth
$r\ge2$.  We list their conjectures, numbered as in \cite{LRT14}.

\begin{conjecture}[{\cite[Conj.~4.1--4.5]{LRT14}}]\label{conj:LRT14}
Let $\mathfrak s=(s_1,\dots,s_r)$ with $r\ge2$.
\begin{enumerate}
\item[(4.1)] If $\mathfrak s$ is zeta-like, then (1) $s_i\le s_{i+1}$ and
  $(q-1)s_i\le s_{i+1}\le(q^2-1)s_i$ for $1\le i<r$, and (2) the tail
  $(s_2,\dots,s_r)$ is Eulerian and the prefix $(s_1,\dots,s_{r-1})$ is
  zeta-like.
\item[(4.2)] Let $q=2$.  If $(s_1,\dots,s_k)$ and $(s_k,\dots,s_r)$ are
  zeta-like and $\sum_{i=1}^rs_i$ is a power of $2$ or a power of $2$
  minus one, then $(s_1,\dots,s_r)$ is zeta-like, unless both tuples are
  $(1,1)$.
\item[(4.3)] (1) Eulerian values of depth $r>1$ occur only in weights
  $p^m(q^k-1)$, and primitive ones only in weights $q(q-1)$ or $q^n-1$ if
  $q>2$, and $2^n-1$ or $2^n$ if $q=2$.  (2) If $q=p$, the weight of a
  zeta-like, non-Eulerian tuple of depth $r>1$ is $p^m$ times a number
  whose base-$p$ digits contain no $0$ and at most one $1$.  (3) The
  smallest weight of a zeta-like value of depth $r$ is $q^{r-1}$.  (4) If
  $q>2$, the smallest weight of an Eulerian value of depth $r$ is
  $q^r-1$, $(q-1)q$ or $q-1$ according as $r>2$, $r=2$ or $r=1$.  (5) The
  weight $q^k$ is not the weight of a zeta-like primitive tuple of depth
  $r$ if $k>r>3$, or if $k>3$ and $r\in\{2,3\}$.
\item[(4.4)] The primitive zeta-like tuples of depth $2$ and weight at
  most $q^2$ are exactly $(i,j(q-1))$ with $1\le i\le q$ and
  $i\le j\le\lfloor(q^2-i)/(q-1)\rfloor$.
\item[(4.5)] For $q=2$, the primitive zeta-like tuples of depth $2$ are
  exactly $(1,1)$, $(1,3)$, $(3,5)$, $(2^n-1,2^n)$ and
  $(2^n,2^{n+1}+2^n-1)$ for $n\ge1$.
\end{enumerate}
\end{conjecture}

In addition, \cite[Conj.~4.6]{LRT14} gives three families of arbitrary
depth with explicit ratios; the first is the case $A=\Fq[t]$ of the family
in Theorem~\ref{thm:cnp} below, and we refer to \cite{LRT14} for the
constants.  Without the word ``primitive'', (4.5) would be false: for $q=2$
the tuple $(1,1)$ is zeta-like, hence so is $(2,2)$, since
$\zeta(2,2)/\zeta(4)=(\zeta(1,1)/\zeta(2))^2$.

A related completeness statement is the list of primitive Eulerian
multizeta values in \cite[\S6.2]{CPY19}, which \cite{CPY19} certify only
up to finite weight bounds.

\subsection{What is known}

It is natural to expect the characterisation to be wide open.  In fact
much of it is settled; Table~\ref{tab:zl-status} summarises.

\begin{theorem}[{\cite[Cor.~4.4.3]{CPY19}}]\label{thm:cpy-tail}
If $\zeta(s_1,\dots,s_r)$ is zeta-like, then each of
$\zeta(s_2,\dots,s_r)$, $\zeta(s_3,\dots,s_r)$, \dots, $\zeta(s_r)$ is
Eulerian.
In particular $s_2,\dots,s_r$ are divisible by $q-1$.
\end{theorem}

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Statement & Status\\
\midrule
4.1(2), tail half & Proved: Theorem~\ref{thm:cpy-tail}\\
4.4; all zeta-like values of weight $\le q^2$, any depth &
  Proved by H.~H.~Le and T.~Ngo~Dac \cite{LeNgoDac22} (we saw only the
  abstract)\\
4.6, all three families with their constants &
  Proved by H.-J.~Chen \cite[Thms.~4.4, 4.5, 5.1, 5.2]{Chen17} (as read
  in \cite{DataZL}); \cite{DataZL} also states, unverified, that this
  covers the families of \cite{KuanLin16}\\
4.1(1); 4.1(2), prefix half & Open\\
4.2, 4.3 beyond weight $q^2$ & Open\\
4.5 & Open (certified up to weight $256$ in \cite{CPY19})\\
Completeness of \cite[\S6.2]{CPY19} & Open\\
\bottomrule
\end{tabularx}
\caption{Status of Conjecture~\ref{conj:LRT14}.  We did not read
\cite{KuanLin16} or \cite{ChenKuan18}, which may settle further depth-two
cases.}
\label{tab:zl-status}
\end{table}

\begin{remark}\label{rem:zl-attribution}
Two attributions are easily confused.  The classification of zeta-like
values of weight at most $q^2$ is due to H.~H.~Le and T.~Ngo~Dac
\cite{LeNgoDac22}.  It is not due to Im--Kim--Le--Ngo~Dac--Pham, whose
paper \cite{IKLNDP24} concerns the Zagier--Hoffman conjectures.  Likewise,
arXiv:2205.09929, which proves Thakur's basis conjecture, is by Chang,
Chen and Mishiba \cite{CCM23}.  It is not a single-author paper of Chen.
\end{remark}

\begin{remark}\label{rem:chen-constant}
The constant in Chen's version of the second family \cite[Thm.~4.4]{Chen17}
looks different from the constant in \cite[4.6(2)]{LRT14}.  In fact they
coincide: the exponent of $[j]$ telescopes to $q^{n+2-j}$, and
$\ell_i=(-1)^iL_i$ in the two normalisations.  The equality was also
confirmed numerically.  One might also expect 4.6(2) to need $q>2$,
because \cite[Thm.~4.4]{Chen17} assumes it.  The identity holds
numerically for $q=2$, $n=0,1,2$, and \cite[Thm.~5.2]{Chen17} covers $q=2$.
\end{remark}

\subsection{Two elementary results}

\begin{proposition}\label{prop:zl-depth2-min}
For every $q$, the smallest weight of a zeta-like tuple of depth $2$ is
$q$, and $(1,q-1)$ is zeta-like.
\end{proposition}

This is the case $r=2$ of Conjecture~\ref{conj:LRT14}(4.3)(3).

\begin{proof}
If $(s_1,s_2)$ is zeta-like, then $(q-1)\mid s_2$ by
Theorem~\ref{thm:cpy-tail}, so $s_2\ge q-1$ and the weight is at least
$1+(q-1)=q$.  For the second claim, take $n=0$, $s_1=1$, $s_2=0$ in
\cite[Thm.~3.1(2)]{LRT14}.  It gives $a=1$, $b=q-1$ and
$\zeta(1,q-1)=\zeta(q)/\ell_1$, with $\ell_1=t-t^q\in K^\times$.
\end{proof}

\begin{proposition}\label{prop:zl-weight-bound}
A zeta-like tuple of depth $r$ has weight at least $1+(r-1)(q-1)$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:cpy-tail}, each of $s_2,\dots,s_r$ is a positive
multiple of $q-1$, and $s_1\ge1$.
\end{proof}

For $r\ge3$ this is far below the conjectured $q^{r-1}$.  If $q>2$ and
$r\ge4$, then Conjecture~\ref{conj:LRT14}(4.3)(4) for the Eulerian tail
of depth $r-1\ge3$ would give weight at least $1+q^{r-1}-1=q^{r-1}$, so
(4.3)(3) would follow.  For $r=3$ this argument gives only
$1+q(q-1)<q^2$, and more is needed.

\begin{remark}\label{rem:zl-consistency}
Every proved family is consistent with the open constraint 4.1.  For
example, $(1,q^2-1)$ attains the upper bound $s_2=(q^2-1)s_1$ exactly, and
the hypothesis of \cite[2.15(a)]{KuanLin16} is the lower bound
$s_2\ge(q-1)s_1$.  (The second check is taken from \cite{DataZL}, whose
source for \cite[2.15(a)]{KuanLin16} we could not trace; it is
unverified.)
\end{remark}

\begin{evidence}\label{ev:zl-scans}
For prime $q$, $S_d(s)$ was computed exactly to working precision from
Carlitz's exponential, and agreed with brute force in $84$ cases.  A tuple
was declared zeta-like when $\zeta(\mathfrak s)/\zeta(w)$, known to
$1500$--$2500$ digits in $1/t$, had a rational approximation from half the
digits that persisted to all of them.  The heights separated sharply:
at most $28$ for accepted tuples and at least $261$ for the rest.  Known
identities, including \cite[Thms.~3.1(5), 3.2]{LRT14}, the formula of
\cite{CPY19} for $\zeta(3,5)$, and the families 4.6(1)--(3) for
$q=2,3,5$, were reproduced, and deliberately wrong constants failed.  The
scans found:
\begin{itemize}
\item $q=2$, depth $2$, $w\le48$: $(1,1)$, $(1,2)$, $(1,3)$, $(2,5)$,
  $(3,4)$, $(3,5)$, $(4,11)$, $(7,8)$, $(8,23)$, $(15,16)$, exactly the
  primitive list of 4.5 up to weight $48$ (the scans skip tuples whose
  entries are all divisible by $p$);
\item $q=2$, depth $3$, $w\le20$: $(1,1,2)$, $(1,2,4)$, $(1,2,5)$, $(1,3,4)$,
  $(3,4,8)$, exactly the list of \cite{CPY19}; depth $4$, $w\le14$: only
  $(1,1,2,4)$;
\item $q=3$, depth $2$, $w\le30$: $17$ tuples, agreeing with 4.4 for
  $w\le9$, and the Eulerian ones $(2,4)$, $(2,6)$, $(6,20)$, $(8,18)$
  agree with \cite{CPY19}; depth $3$, $w\le14$: only $(1,2,6)$;
\item $q=5$, depth $2$, $w\le32$: exactly the $15$ tuples of 4.4, and none
  of weight $26$--$32$.
\end{itemize}
Whenever the data could decide them, 4.1(1), 4.1(2), 4.2 and 4.3(1)--(3)
were checked ($203$ checks), with no violation.  The scans cover only
prime $q$ and lie inside ranges that \cite{CPY19} already certified.
\end{evidence}

\begin{question}\label{q:zl}
The open core of Conjecture~\ref{conj:LRT14} is completeness above weight
$q^2$.  A proof would seem to need a uniform bound on the solutions of the
Frobenius difference systems of \cite{CPY19} and \cite[Thm.~4.2]{Chen17}
in terms of the $q$-adic shape of $\mathfrak s$, and hence control of the
Anderson--Thakur polynomials.  The prefix half of 4.1(2) has no known
motivic mechanism: the argument of \cite{CPY19} reaches only tails.
\end{question}

\section{Higher genus: the conjectures of Lara Rodr\'iguez and Thakur}\label{sec:highergenus}

We use the rings (i)--(iv) of Section~\ref{sec:notation} and
Definition~\ref{def:general-A}.  Following \cite{CNP23}, the displays
quoted from that paper write $\theta$ and $\eta$ for the coordinates $x$
and $y$.

\begin{conjecture}[{\cite[Conj.~3.1]{LRT20}}]\label{conj:LRT20-1}
For every $A$ of class number one with constant field $\Fq$, the values
$\zeta_A(q^n-1,(q-1)q^n,\dots,(q-1)q^{n+k})$ are zeta-like.
\end{conjecture}

\begin{conjecture}[{\cite[Conj.~3.3]{LRT20}}]\label{conj:LRT20-3}
Let $R_n=\zeta_A(q^n-1,(q-1)q^n)/\zeta_A(q^{n+1}-1)$.  In case (i),
\[
 R_n=\frac{x^{2^{n+1}}+x^2}{y^{2^{n+1}}+y+x^{2^{n+1}+1}+x},
\]
and in cases (ii)--(iv), $R_n$ is given by the explicit rational
functions of \cite[Conj.~3.3]{LRT20}.
\end{conjecture}

It is natural to expect these conjectures to be open.  In fact both are
theorems.

\begin{theorem}[{\cite[Thm.~2]{CNP23}}]\label{thm:cnp}
Let $A$ be any base ring with $d_\infty=1$, with Hilbert class field $H\subset K_\infty$, and
let $n\ge1$.  For every $k\ge0$ there is an explicitly computable
$\alpha_{n,k}\in H$ such that
\[
 \zeta_A\bigl(q^n-1,(q-1)q^n,\dots,(q-1)q^{n+k-1}\bigr)
 =\alpha_{n,k}\,\zeta_A(q^{n+k}-1).
\]
In particular these values are Eulerian.
\end{theorem}

If $A$ has class number one, then $H=K$, and Theorem~\ref{thm:cnp} gives
Conjecture~\ref{conj:LRT20-1} (with the indexing shifted by one).
Chung, Ngo~Dac and Pellarin also prove that their $\alpha_{n,1}$ agree
with the formulas of Conjecture~\ref{conj:LRT20-3} in all four cases; the
theorem is stated in \cite{CNP23} as ``Conjecture~3.3 of \cite{LRT20}
holds''.  An exact comparison of the two formulas in the function field
of each curve gives agreement for $n\le6$, $4$, $3$, $6$ in cases
(i)--(iv) (\cite{DataHG}, \texttt{src/algebraic\_check.sage}).

\begin{remark}\label{rem:rteg2}
The second line of the display in \cite{CNP23} restating case (ii) of
Conjecture~\ref{conj:LRT20-3} has the numerator
$(X-\theta)(Y-\eta)^2-X^2+(-\theta^3+1)X+\theta^2-\theta$, where
$X=\theta^{3^n}$ and $Y=\eta^{3^n}$.  Expanding the first line gives
\[
 (X-\theta)(-X-\theta^3-\theta+1)=-X^2+(1-\theta^3)X+\theta^4+\theta^2-\theta,
\]
so the constant $\theta^4$ is missing from the second line.  With the term
dropped, the displayed formula disagrees with both \cite{LRT20} and the
formula proved in \cite{CNP23} for $n=1,\dots,4$.  The later computation
in the proof of \cite{CNP23} uses the correct expression, so this is a
typographical slip and does not affect the theorem.
\end{remark}

\begin{remark}\label{rem:classnumber}
Lara Rodr\'iguez and Thakur state the family only for class number one,
and they doubt the existence of single zeta-like values in higher class
number.  By Theorem~\ref{thm:cnp}, however, the family is Eulerian for
every $A$ with ratio in $H$.  Class number one is needed only to place the
ratio in $K$.
\end{remark}

\begin{evidence}\label{ev:hg}
It is natural to expect that, as in genus $0$, many simple tuples such as
$(1,1)$ are zeta-like in higher genus.  The computations below find the
family of Theorem~\ref{thm:cnp} and nothing else among the tuples tested.
For $q=2$, the values in cases (i) and (iv) were recomputed by summing
over orbits of $y\mapsto y+1$, to $t$-adic precision $700$.  For
$n=1,\dots,4$ the ratio $\zeta(2^n-1,2^n)/\zeta(2^{n+1}-1)$ matched
Conjecture~\ref{conj:LRT20-3} to that precision.  As a control,
substituting the $n=1$ prediction for $n=2$ fails at valuation $2$.
Rational reconstruction also found low-degree ratios for
$\zeta(1,2,4)/\zeta(7)$, $\zeta(3,4,8)/\zeta(15)$ and
$\zeta(1,2,4,8)/\zeta(15)$ in both cases.  In case (i) it suggests
\[
 x(x+1)(x^8+x^6+x^5+x^3+1)\,\zeta(1,2,4)=(x^2+x+1)\,\zeta(7)
\]
(degree-$(2,9)$ reconstruction from $600$ coefficients, numerical only).
Theorem~\ref{thm:cnp} implies that some identity of this shape holds;
this explicit form was not compared with the closed formula for
$\alpha_{n,k}$.  Conversely, no rational ratio of degree up to about $305$
exists, in case (i) or case (iv), for any of
$\zeta(1,1)/\zeta(2)$, $\zeta(1,3)/\zeta(4)$, $\zeta(3,1)/\zeta(4)$,
$\zeta(2,1)/\zeta(3)$, $\zeta(1,5)/\zeta(6)$, $\zeta(5,1)/\zeta(6)$,
$\zeta(1,6)/\zeta(7)$, $\zeta(1,2,1)/\zeta(4)$, $\zeta(2,2,3)/\zeta(7)$ and
$\zeta(3,4,1)/\zeta(8)$.  This is consistent with the statement of
\cite{LRT20} that $\zeta(1,1)$ is not zeta-like in case (i), but it rules
out only ratios of bounded height.
\end{evidence}

\begin{question}\label{q:hg}
The following speculations of \cite{LRT20} are not numbered conjectures
there, and we know of no work on them after \cite{CNP23}; our search was
not exhaustive.
\begin{enumerate}
\item Is the family of Theorem~\ref{thm:cnp} the only primitive zeta-like
  family for the rings (i)--(iv)?
\item In higher genus, are zeta-like values (rational ratio) and Eulerian
  values (algebraic ratio) the same?
\item In higher class number, when does $\alpha_{n,k}\in H$ lie in $K$,
  and which $H$-linear combinations over ideal classes are Eulerian?
\item Are the Frobenius difference equations of \cite[Rem.~4]{LRT20}
  solvable, giving a finite-level mechanism (which \cite{CNP23} bypass)?
\item Are there zeta-like examples for the Dedekind-type relative zeta
  values of \cite[\S6]{LRT20}?
\end{enumerate}
\end{question}

\section{Relations among multizeta values}\label{sec:relations}

\subsection{Setting}
Let $\mathcal P=\Kbar[X_{\mathfrak s}]$ be the polynomial ring in one
variable for each tuple $\mathfrak s$ (including the empty tuple), graded
by weight, and let $\ev\colon\mathcal P\to\C_\infty$ be the
$\Kbar$-algebra map $X_{\mathfrak s}\mapsto\zeta(\mathfrak s)$, with
$\zeta(\emptyset)=1$.  For tuples $\mathfrak s,\mathfrak t$ there is an
explicit $\F_p$-linear combination $\mathfrak s*\mathfrak t$ of tuples of
weight $w(\mathfrak s)+w(\mathfrak t)$ with
$\zeta(\mathfrak s)\zeta(\mathfrak t)=\zeta(\mathfrak s*\mathfrak t)$
\cite{Thakur2010Shuffle}; see also \cite[\S2.3]{CCM23}.  Let $V_w$ be the
$\Kbar$-span of the $X_{\mathfrak s}$ of weight $w$, and
$R_w=\ker(\ev)\cap V_w$ the space of linear relations of weight $w$.
Put $D_1=t^q-t$.  The \emph{fundamental binary relation} is
\begin{equation}\label{eq:R1}
 R_1:\qquad X_{(q)}+D_1X_{(1,q-1)},\qquad\text{that is,}\quad
 \zeta(q)+D_1\zeta(1,q-1)=0.
\end{equation}
It holds by Proposition~\ref{prop:zl-depth2-min}, since $\ell_1=-D_1$.

\begin{theorem}[{\cite[Thm.~2.2.1, Cor.~2.2.2]{Chang14}}]\label{thm:chang}
Let $w_1,\dots,w_\ell$ be distinct positive integers, and for each $i$ let
$V_i$ be a finite set of monomials in multizeta values of total weight
$w_i$ that is linearly independent over $K$.  Then $\{1\}\cup\bigcup_iV_i$
is linearly independent over $\Kbar$.  Consequently the $\Kbar$-algebra
$\mathcal Z$ generated by all multizeta values is
$\Kbar\oplus\bigoplus_{w\ge1}\mathcal Z_w$, graded by weight; it is
defined over $K$ (the natural map $\Kbar\otimes_K\mathcal Z^K\to\mathcal Z$
from the $K$-algebra $\mathcal Z^K$ is bijective); and every nontrivial
monomial in multizeta values is transcendental over $K$.
\end{theorem}

\begin{theorem}[{\cite{CCM23}, \cite{IKLNDP24}}]\label{thm:dimension}
Let $d_w$ be the dimension over $K$ of the $K$-span of the multizeta
values of weight $w$.  Then $\sum_{w\ge1}d_wx^w=x(1-x^{q-1})/(1-2x+x^{q+1})$.
In particular $d_w=2^{w-1}$ for $w<q$ and $d_q=2^{q-1}-1$.
\end{theorem}

The two papers proved this independently; the case of weights below a
bound is in \cite{NgoDac21}.  The values of $d_w$ follow by comparing
coefficients in $(1-2x+x^{q+1})\sum d_wx^w=x-x^q$.

\subsection{Shuffle-type relations do not suffice}

It is natural to expect that all algebraic relations among multizeta
values follow from the shuffle (product) relations, perhaps together with
the Frobenius relations $\zeta(\mathfrak s)^p=\zeta(p\mathfrak s)$ and
Carlitz's Eulerian evaluations.  In fact this fails in weight $q$ for
every $q$.

\begin{theorem}\label{thm:not-shuffle}
Let $I\subset\mathcal P$ be the ideal generated by
\begin{enumerate}
\item $X_\emptyset-1$ and $X_{\mathfrak s}X_{\mathfrak t}-X_{\mathfrak s*\mathfrak t}$
  for all $\mathfrak s,\mathfrak t$;
\item $X_{\mathfrak s}^p-X_{p\mathfrak s}$ for all $\mathfrak s$;
\item every weight-homogeneous polynomial $G\in\Kbar[X_{(m(q-1))}:m\ge1]$
  with $\ev(G)=0$ (the relations given by Carlitz's evaluations
  $\zeta(m(q-1))\in K^\times\pit^{\,m(q-1)}$, written without a variable
  for $\pit$).
\end{enumerate}
Then $I\subset\ker(\ev)$, but $R_1\notin I$.  In fact $I\cap V_q=0$.
\end{theorem}

The argument is elementary, and we claim no novelty for it.

\begin{proof}
All generators are relations, so $I\subset\ker(\ev)$.  Every generator is
weight-homogeneous (the generators $X_\emptyset-1$ only in the sense of a
grading in which $X_\emptyset$ has weight $0$), so $I$ is a graded ideal and
$I\cap V_q$ is spanned by products $m\cdot g$ of monomials $m$ and
generators $g$ of weight at most $q$.

The generators of types (1) and (2) have coefficients in $\F_p$.  Let $G$
be a nonzero generator of type (3), of weight $w$.  If $w<2(q-1)$, then
$G$ is a scalar multiple of the single variable $X_{(q-1)}$ (and $w=q-1$),
which is impossible because $\zeta(q-1)\ne0$.  So $w\ge2(q-1)$, which
exceeds $q$ when $q\ge3$.  For $q=2$, the weight-two
relations among $\zeta(1),\zeta(2)$ are multiples of $X_{(1)}^2-X_{(2)}$,
which has coefficients in $\F_2$.  Hence in all cases the generators of
weight at most $q$ are $\F_p$-rational, and
$I\cap V_q=\Kbar\otimes_{\F_p}W$, where $W$ is the $\F_p$-span of the
$\F_p$-rational elements of $I\cap V_q$.  (Indeed, the weight-$\le q$ part
of $I$ is the scalar extension of the corresponding part of the ideal over
$\F_p$ generated by the same generators, and $V_q$ is defined over $\F_p$;
the intersection of two subspaces defined over $\F_p$ is the scalar
extension of the intersection of their $\F_p$-forms.)

On the other hand $I\cap V_q\subset R_q$.  There are $2^{q-1}$ tuples of
weight $q$ and, by Theorem~\ref{thm:dimension} and
Theorem~\ref{thm:chang}, their values span a space of dimension
$2^{q-1}-1$ over $\Kbar$.  So $R_q$ is a line, and by \eqref{eq:R1} it is
spanned by $X_{(q)}+D_1X_{(1,q-1)}$.  A nonzero $\F_p$-rational vector on
this line would have coordinate ratio $D_1\in\F_p$, which is false.  Hence
$W=0$ and $I\cap V_q=0$.  Since $R_1\in V_q$ is nonzero, $R_1\notin I$.
\end{proof}

The proof uses neither associativity of $*$ nor any identity beyond the
listed generators.  It shows only that the ideal is too small in weight
$q$.  Theorem~\ref{thm:todd-hu} below identifies what is missing.

\begin{remark}\label{rem:pi-variant}
The encoding of Carlitz's evaluations matters.  If a variable $\Pi$ for
$\pit$ is adjoined and the evaluations are written as
$X_{(m(q-1))}-c_m\Pi^{m(q-1)}$ with $c_m\in K^\times$, then already
$X_{(q-1)}-c_1\Pi^{q-1}$ has weight $q-1<q$ and a coefficient outside
$\F_p$, and the argument above does not apply as written.  We have not
analysed that variant; see Question~\ref{q:mz}.
\end{remark}

\begin{remark}\label{rem:not-thakur}
The statement ``all relations come from shuffles'' is sometimes attributed
to Thakur.  Thakur says the opposite.  In
\cite[pp.~2319--2320]{Thakur2009Relations} he separates shuffle-type
relations with $\F_p$-coefficients from Euler-type relations with
$\F_p(t)$-coefficients, and writes that a simple description of all
identities is not known even conjecturally.  The only published
all-relations conjecture we know is Todd's \cite[Conj.~5.1]{Todd18}, which
uses one weight-$q$ relation together with operators, not shuffles alone.
\end{remark}

\begin{remark}\label{rem:two-eulerian}
``Eulerian relation'' has two readings.  If it means Carlitz's
evaluations of $\zeta(w)$ for $(q-1)\mid w$, then the expectation is false
by Theorem~\ref{thm:not-shuffle}.  If it means Thakur's Euler-type
$K$-linear relations within one weight, such as
$\zeta(m,m(q-1))=\zeta(mq)/\ell_1^{\,m}$
\cite[Thm.~5(2)]{Thakur2009Relations}, then the expectation is true but
empty until the generating relations are specified.
Theorem~\ref{thm:todd-hu} specifies them: $R_1$ suffices.
\end{remark}

\subsection{Todd's conjecture and its resolution}

Todd \cite{Todd18} works with \emph{relations of power sums}: families
$R=(R(d))_{d\ge0}$, where $R(d)$ is a $K$-linear combination of the
iterated power sums $S_d(\mathfrak s)=\sum_{d=d_1>d_2>\dots}S_{d_1}(s_1)
\cdots S_{d_r}(s_r)$ of one weight $w$ that vanishes for every $d$; summing
over $d$ turns such a family into an element of $V_w$ lying in $R_w$.  The
binary relation $R_1(d)=S_d(q)+D_1S_{d+1}(1,q-1)$ is of this kind
\cite[\S3]{Todd18}, and its sum over $d$ is \eqref{eq:R1}.  Todd defines
operators $B_U$ and $C_V$, indexed by tuples $U,V$, on such families; for
instance $B_U(R)(d)=S_d(U)\sum_{j<d}R(j)$ and
$C_V(R)(d)=R(d)\,S_{<d+1}(V)$.  Chang, Chen and Mishiba use a variant
$B^*_U$.  We do not reproduce the definitions, for which we refer to
\cite[\S3]{Todd18} and \cite[\S5]{CCM23}.  For $w\ge1$ let $\mathcal R_w$
(resp.\ $\mathcal R^*_w$) be the $K$-span, in $V_w$, of the weight-$w$
images of $R_1$, $B_U(R_1)$, $C_V(R_1)$ and $B_UC_V(R_1)$ (resp.\ the
same with $B^*_U$) over all $U,V$.

\begin{theorem}\label{thm:todd-hu}
Let $J\subset\mathcal P$ be the ideal generated by $X_\emptyset-1$ and the
$X_{\mathfrak s}X_{\mathfrak t}-X_{\mathfrak s*\mathfrak t}$.
\begin{enumerate}
\item\label{item:todd-star} $\ker(\ev)=J+\sum_w\Kbar\,\mathcal R^*_w$.
\item\label{item:todd-B} If the main theorem of the preprint \cite{Hu26}
  holds, then also $\ker(\ev)=J+\sum_w\Kbar\,\mathcal R_w$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \eqref{item:todd-star}]
Clearly $J\subset\ker(\ev)$, and the elements of $\mathcal R^*_w$ are
relations.  Conversely, let $F\in\ker(\ev)$.  Using the generators of $J$,
reduce $F$ modulo $J$ to the form $c_0+\sum_w\ell_w$ with $c_0\in\Kbar$
and $\ell_w\in V_w$ \cite[Prop.~2.3.5(1)]{CCM23}.  By
Theorem~\ref{thm:chang}, $c_0=0$ and $\ev(\ell_w)=0$ for each $w$, and each
$\ell_w$ lies in $\Kbar\otimes_KR^K_w$, where $R^K_w$ is the space of
$K$-linear relations of weight $w$.  Finally
$R^K_w=\mathcal R^*_w$ by \cite[Thm.~5.4.2]{CCM23}.
\end{proof}

\begin{proof}[Proof of \eqref{item:todd-B}]
The same argument applies with $R^K_w=\mathcal R_w$, which is
\cite[Thm.~1.5]{Hu26}.
\end{proof}

The theorem is an assembly of published results, and we claim no novelty
for it.  Part~\eqref{item:todd-star} is unconditional.  Part
\eqref{item:todd-B} depends on \cite{Hu26}, an unrefereed preprint
(arXiv v2, October 2026) whose proofs we have not checked.  Its abstract
states the $B$ form of Todd's conjecture and credits the $B^*$ form to
\cite{CCM23}.  In weights $w<q$ there are no linear relations, and in
weight $q$ the only one is $K\cdot R_1$.  Since $B_U(R)(d)$ and $C_V(R)(d)$
are built from products of power sums, all relations are shuffle-type
relations at the level of fixed-degree power sums, provided one starts
from the single non-shuffle seed $R_1$.

\begin{evidence}\label{ev:fp-rational}
One might expect that $\F_p$-rational linear relations among multizeta
values do not occur, so that $\F_p$-rationality would characterise
shuffle-type relations.  Truncated-series computations contradict this
for $q=2$.  They found $\F_2$-rational relations in weights $5$, $6$, $7$,
spanning spaces of dimensions $1$, $4$, $13$; in weight $5$,
\[
 \zeta(1,1,3)+\zeta(1,2,2)+\zeta(2,1,2)+\zeta(3,1,1)+\zeta(4,1)=0.
\]
The partial sums over $d\le D$ of this relation have valuations
$8,16,\dots,2048$ for $D\le9$.  One weight-$7$ relation holds exactly at
every partial sum:
\begin{multline*}
\zeta(2,1,1,3)+\zeta(2,1,2,2)+\zeta(2,1,4)+\zeta(2,2,1,2)+\zeta(2,2,3)\\
+\zeta(2,3,1,1)+\zeta(2,3,2)+\zeta(2,4,1)+\zeta(3,1,3)+\zeta(3,2,2)=0.
\end{multline*}
None were found for $q=3$ ($w\le6$), $q=4$ ($w\le5$) or $q=5$ ($w\le5$);
the full relation rank for $q=5$, $w=5$ was not recomputed at the
precision described below.
The relation ranks agreed with $2^{w-1}-d_w$ for $q=2$ ($w\le6$), $q=3$
($w\le5$) and $q=4$ ($w\le4$).  The product formula was checked exactly
against partial sums in $1300$ cases.

Such computations need care with precision.  Deep multizeta values have
large valuation; for instance $\val_\infty\zeta(1,1,1,1,1)=780$ when
$q=5$.  The expansions are also sparse modulo $q-1$, because
$t\mapsto\lambda t$ ($\lambda\in\Fq^\times$) scales $S_d(k)$ by
$\lambda^{-dk}$.  At low precision both effects produce spurious
relations.  The computations above used precision at least
$\max_{\mathfrak s}\val_\infty\zeta(\mathfrak s)+3(q-1)N$, where $N$ is the
number of unknowns.
\end{evidence}

\begin{question}\label{q:mz}
\begin{enumerate}
\item Is $R_1$ a consequence of comparing a harmonic product with the
  $q$-shuffle product through a transfer between multizeta values and
  Carlitz multiple polylogarithms?  Todd notes that no shuffle analogue of
  $R_1$ is known.
\item Are the $\F_2$-rational relations of Evidence~\ref{ev:fp-rational}
  explicit images of $R_1$ under Todd's operators?  If $*$ is associative,
  they do not lie in $J$.
\item Can Theorem~\ref{thm:todd-hu} be extended to include $\pit$?  This
  needs the zeta-like classification of Section~\ref{sec:zetalike}.
\end{enumerate}
\end{question}

\section{Zeros of Goss zeta functions}\label{sec:goss}

\subsection{Setting}
For a finite place $v$ of degree $D$, Goss's $v$-adic zeta function of
$A=\Fq[t]$ is
\[
 \zeta_v(x,y)=\sum_{d\ge0}x^d\sum_{a\in A_{+,d},\,v\nmid a}a^{y},
\]
an entire function of $x\in\C_v$ for each $y$ in a suitable $p$-adic
space; for an integer $y=-k$ the coefficient of $x^d$ is $S_{d,v}(k)$
\cite[2.3]{Thakur2013Vadic}.  The zeros in $x$ are read off the Newton
polygon of the points $(d,v_d(k))$: a segment of slope $\lambda$ and
horizontal length $m$ corresponds to $m$ zeros, counted with
multiplicity, of valuation $-\lambda$.  We call $\lambda$ a \emph{slope}
and $m$ its \emph{multiplicity}.  We use the same sign convention at
$\infty$: Goss's zeta function is $\sum_dx^d\sum_{a\in A_{+,d}}a^{y}$ up to
the normalisation of \cite[2.3]{Thakur2013Vadic}, so for an integer
$y=m\ge1$ the coefficients are the power sums
$S_d(-m)=\sum_{a\in A_{+,d}}a^{m}$, which vanish for large $d$, and the zeros
are read off the points $(d,\val_\infty S_d(-m))$.  The same applies to a
general base ring (Definition~\ref{def:general-A}).

\begin{definition}\label{def:goss-general}
Let $A$ be as in Definition~\ref{def:general-A}, with $\infty$ of degree
$d_\infty$ and residue field of order $r=q^{d_\infty}$, and fix $y\in\Z_p$.
\begin{enumerate}
\item The multiset of \emph{real parts} $R_A(y)$ is the multiset of the
  numbers $d_\infty\cdot\val_\infty(x)$ over the zeros $x$ of Goss's zeta
  function $\zeta_A(x,y)$, counted with multiplicity
  \cite[\S1.1.3]{KMU23}.  It is determined by the $\infty$-adic Newton
  polygon.  Kramer-Miller and Upton write the $\infty$-adic zeta function
  with $a^{-y}$, so our $y$ at $\infty$ is their $-y$; at $v$ the two
  conventions agree.  We write $R_{\mathrm{line}}(y)$ for $R_A(y)$ when
  $A=\Fq[t]$, and drop $y$ when it is clear.
\item For a finite place $v$ of $A$ of degree $d_v$ (for $A=\Fq[t]$,
  $d_v=D$), the \emph{identity
  component} of Goss's $v$-adic zeta function is its restriction
  $\zeta_{A,v}(x,1,y)$ to the characters with trivial Teichm\"uller part
  \cite[\S1.2.3, Def.~2.17, Rem.~2.18]{KMU23}.  For $A=\Fq[t]$ and an
  integer $y$ divisible by $q^{d_v}-1$, it equals $\zeta_v(x,y)$.
\item A \emph{trivial zero} is a zero forced by the missing Euler factor
  at $\infty$ (respectively at $v$) at the values of $y$ corresponding to
  the negative integers $-k$ with $(r-1)\mid k$ (respectively
  $(q^{d_v}-1)\mid k$); it is \emph{regular} if its order equals the order
  forced by that factor and \emph{irregular} otherwise
  \cite[\S1.1.3, \S1.2.2]{KMU23}.
\end{enumerate}
\end{definition}

\begin{theorem}[Wan, Diaz-Vargas, Poonen, Sheats; see {\cite{Sheats98}}]\label{thm:rh-infty}
For $A=\Fq[t]$ and every $y\in\Z_p$, every element of $R_{\mathrm{line}}(y)$
has multiplicity one.
\end{theorem}

Kramer-Miller and Upton \cite{KMU23} treat ordinary curves.  Their paper is
an unrefereed v1 preprint, and Proposition~\ref{prop:kmu-slope} below
appears to contradict one of its statements, so we record their results as
claims.

\begin{claimed}[{\cite[Thm.~1.5]{KMU23}}, unrefereed]\label{claim:kmu-infty}
For each $y\in\Z_p$ and $r=q^{d_\infty}$ there is a (possibly finite)
increasing sequence of positive integers $\alpha_{r,1}<\alpha_{r,2}<\cdots$,
depending only on $y$ and $r$, such that for every ordinary $X$, $R_A(y)$
consists of $0$ with multiplicity $g-1+d_\infty$ together with
$\alpha_{r,i}(r-1)$ with multiplicity $d_\infty$ for each $i$.
\end{claimed}

\begin{claimed}[{\cite[Thm.~1.10]{KMU23}}, unrefereed]\label{claim:kmu}
Let $X$ be ordinary, $v$ a place of $A$ of degree $d_v$, $r_v=q^{d_v}$,
and $y\in\Z_p$.  The $v$-adic Newton slopes of
$x\mapsto\zeta_{A,v}(x,1,y)$ are $0$ with multiplicity
$g-1+d_v+d_\infty$,
together with $\alpha_{r_v,i}/d_v$ with multiplicity $d_v$ for each $i$.
\end{claimed}

In \cite{KMU23}, Claimed result~\ref{claim:kmu} is deduced from Claimed
result~\ref{claim:kmu-infty}, applied to the ring of functions on $X$
regular away from $v$, by the comparison \cite[Thm.~1.8,
Cor.~2.20]{KMU23}.  For $A=\Fq[t]$, Claimed
result~\ref{claim:kmu-infty} contains Theorem~\ref{thm:rh-infty}.

\subsection{Two lemmas on \texorpdfstring{$v$}{v}-adic power sums}

\begin{lemma}\label{lem:additive}
Let $W\subset A$ be an $\Fq$-subspace of dimension $n\ge1$.  Then
$\sum_{w\in W}w^m=0$ for $0\le m<q^n-1$.
\end{lemma}

\begin{proof}
The polynomial $P(X)=\prod_{w\in W}(X-w)$ is $\Fq$-linear,
$P(X)=\sum_{i=0}^na_iX^{q^i}$ with $a_n=1$, and $a_0\ne0$ because its
roots are simple.  Hence $P'(X)=a_0$, and
\[
 \sum_{m\ge0}\Bigl(\sum_{w\in W}w^m\Bigr)X^{-m-1}
 =\sum_{w\in W}\frac{1}{X-w}=\frac{P'(X)}{P(X)}=\frac{a_0}{P(X)}
 \in a_0X^{-q^n}\bigl(1+X^{-1}\Fq(t)[[X^{-1}]]\bigr).
\]
Comparing coefficients of $X^{-m-1}$ with $m+1<q^n$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:LB}
Let $v$ have degree $D$, let $k\in\Z$, and let $d\ge D$.  Then
$v_d(k)\ge q^{d-D}-1$.
\end{lemma}

The trivial bound of \cite[3.6]{Thakur2013Vadic} grows only linearly in
$d$; this bound grows exponentially.

\begin{proof}
For $d=D$ there is nothing to prove, so let $n=d-D\ge1$ and let $W$ be the
space of polynomials of degree less than $n$.  If $a\in A_{+,d}$ and
$v\nmid a$, then every element of $a+vW$ is monic of degree $d$ and prime
to $v$.  Conversely, two such elements $a,a'$ with $v\mid a-a'$ satisfy
$a-a'\in vW$.  So the set summed in $S_{d,v}(k)$ is a disjoint union of
cosets $a+vW$.  For one coset, in $K_v$,
\[
 \sum_{w\in W}(a+vw)^{-k}
 =a^{-k}\sum_{w\in W}\Bigl(1+\frac{v}{a}w\Bigr)^{-k}
 =a^{-k}\sum_{m\ge0}\binom{-k}{m}\Bigl(\frac{v}{a}\Bigr)^m\sum_{w\in W}w^m,
\]
which converges because $\val_v(v/a)=1$ and $W\subset A$.  By
Lemma~\ref{lem:additive}, the terms with $m<q^n-1$ vanish, and the others
have valuation at least $q^n-1$.
\end{proof}

\begin{lemma}\label{lem:L}
Let $v$ have degree $D$ and a root $\omega\in\F_{q^D}$.  Let $b\ge1$,
$c\ge0$ and $d\ge0$ be integers, and put $k_n=bq^n-c$.  For
$r\in\Z/D\Z$ let
\[
 G_r(\varepsilon,\delta)=\sum_{a\in A_{+,d},\,v\nmid a}
 a(\omega+\varepsilon)^c\,a(\omega^{q^r}+\delta)^{-b}
 \in\F_{q^D}[\varepsilon][[\delta]],
\]
and let $T_{M,J}(r)$ be its coefficient of $\varepsilon^J\delta^M$.  If
$q^n>cd$ and $r\equiv n\pmod D$, then $v_d(k_n)=q^nM+J$, where $(M,J)$ is
the lexicographically least pair (first $M$, then $J$) with
$T_{M,J}(r)\ne0$, and $v_d(k_n)=\infty$ if there is none.
\end{lemma}

\begin{proof}
Since $v$ is separable, $t\mapsto\omega+\varepsilon$ embeds $K_v$ into
$\F_{q^D}((\varepsilon))$ with $\val_v$ equal to the
$\varepsilon$-adic order.  The coefficients of $a$ lie in $\Fq$, so
$a(\omega+\varepsilon)^{q^n}=a(\omega^{q^n}+\varepsilon^{q^n})
=a(\omega^{q^r}+\varepsilon^{q^n})$, which is a unit because
$\omega^{q^r}$ is a root of $v$ and $v\nmid a$.  Therefore
\[
 S_{d,v}(k_n)\mapsto\sum_a a(\omega+\varepsilon)^c\,
 a(\omega^{q^r}+\varepsilon^{q^n})^{-b}
 =G_r(\varepsilon,\varepsilon^{q^n})
 =\sum_{M,J}T_{M,J}(r)\,\varepsilon^{J+q^nM}.
\]
Here $0\le J\le cd<q^n$, because $a(\omega+\varepsilon)^c$ has degree $cd$
in $\varepsilon$.  So $(M,J)\mapsto J+q^nM$ is injective and increasing for
the lexicographic order, and the order of the series is $J+q^nM$ for the
least pair with $T_{M,J}(r)\ne0$.
\end{proof}

\begin{corollary}\label{cor:L-shape}
In the setting of Lemma~\ref{lem:L}, there are $n_0$ and integers $M_r$,
$J_r$ ($r\in\Z/D\Z$) such that $v_d(bq^n-c)=q^nM_r+J_r$ for all $n\ge n_0$
with $n\equiv r\pmod D$, unless these valuations are infinite.  Hence any
conjectured formula of the form $q^nM'_r+J'_r$ holds for all $n\ge n_0$
as soon as it holds for two values of $n\ge n_0$ in each residue class.
\end{corollary}

\begin{proof}
Take $n_0$ with $q^{n_0}>cd$.  In Lemma~\ref{lem:L} the coefficients
$T_{M,J}(r)$ depend on $n$ only through $r$, so the least pair
$(M_r,J_r)$ does too, which gives the first claim.  If
$q^nM'_r+J'_r=q^nM_r+J_r$ for two distinct $n$ in one class, subtracting
gives $M'_r=M_r$ and then $J'_r=J_r$.
\end{proof}

\subsection{Refutations and corrections}

\subsubsection*{A slope of multiplicity one}
It is natural to expect, from Claimed result~\ref{claim:kmu} applied to $\Fq[t]$
(genus $0$, $\infty$ of degree $1$, and ordinary), that at a place $v$ of
degree $d_v=2$ every nonzero slope of $\zeta_v(x,y)$ on the identity
component has even multiplicity.  We find a slope of multiplicity one.

\begin{proposition}[computer-assisted]\label{prop:kmu-slope}
Let $q=2$, $v=t^2+t+1$ and $k=27$.  Then
\[
 \bigl(v_d(27)\bigr)_{d=0}^{6}=(0,1,0,6,33,75,198),
\]
and the Newton polygon of $\sum_dS_{d,v}(27)x^d$ begins with the slope
$0$ of multiplicity $2$, followed by the slope $6$ of multiplicity $1$.
\end{proposition}

\begin{proof}
The seven valuations were computed exactly from the power series of
$a(\omega+\varepsilon)^{-27}$ in $\F_4[[\varepsilon]]$, where $\omega$ is a
root of $v$ (see the proof of Lemma~\ref{lem:L}), by two independent
implementations (\cite{DataGZ}, \texttt{code/vadic.py}; and a separate
direct summation, \cite{Checks}, \texttt{independent\_check.py}).  The points
$(0,0)$, $(1,1)$, $(2,0)$ give the slope $0$ with multiplicity $2$.  The
line through $(2,0)$ and $(3,6)$ is $y=6(x-2)$.  The points with
$4\le d\le6$ lie strictly above it ($33>12$, $75>18$, $198>24$), and for
$d\ge7$ Lemma~\ref{lem:LB} gives $v_d(27)\ge2^{d-2}-1>6(d-2)$.  Hence
$(3,6)$ is a vertex, the segment from $(2,0)$ to $(3,6)$ is an edge, and
the next slope is larger than $6$.
\end{proof}

The exact values for $d\le11$ in \cite{DataGZ}
(\texttt{data/vadic\_np\_certified.json}), combined with
Lemma~\ref{lem:LB}, certify the initial slopes $0,0,6,27,42,123$, so the
slope $27$ also has multiplicity one; this part rests on a single
implementation.  The point $(3,6)$ lies below the chord from
$(2,0)$ to $(4,33)$; the endpoints of the predicted blocks are matched,
and only interior vertices dip.

\begin{remark}[needs human verification]\label{rem:kmu-conflict}
Under our reading of \cite{KMU23}, Proposition~\ref{prop:kmu-slope}
contradicts Claimed result~\ref{claim:kmu}.  The exponent $y=-27$ is divisible by
$q^{d_v}-1=3$, so the Teichm\"uller factors $\omega_v(a)^y$ are trivial
and Goss's series coincides with $\zeta_{A,v}(x,1,-27)$ of
\cite[Def.~2.17, Rem.~2.18]{KMU23}.  Rescaling $x$ by a unit does not
change multiplicities.  Claimed result~\ref{claim:kmu} then requires the slope $0$
with multiplicity $g-1+d_v+d_\infty=2$, which is what we find, and every nonzero
slope with multiplicity divisible by $d_v=2$, which fails for the slope $6$.
Since \cite[Thm.~1.10]{KMU23} follows from \cite[Thm.~1.5]{KMU23} applied
to the ring of functions regular off $v$ on $\mathbb P^1$ (genus $0$, with
the place at infinity of degree $2$), either that case of
\cite[Thm.~1.5]{KMU23} or the comparison \cite[Cor.~2.20]{KMU23} would
have to fail.  We have not audited the proofs in \cite{KMU23}, a v1
preprint, and the conflict should be checked by a human expert before it
is relied on.

The same phenomenon occurs (by the same certified method, in a single
implementation \cite{DataGZ}) for this $v$ at $k=3,6,12,15,51,54$; for $q=2$,
$v=t^3+t+1$ at $k=7,14,21,42$ (at $k=21$ a pair occurs where a triple is
required); and for $q=3$, $v=t^2+1$ at $k=8,16,24,40,48$.  So it is not
tied to $p\mid d_v$.
\end{remark}

\subsubsection*{Thakur's closed form in \texorpdfstring{\cite[9.1(IV)]{Thakur2013Vadic}}{9.1(IV)}}
Let $q=2$ and $v=t^2+t+1$, and put
$f(n,d)=v_d(5\cdot2^n-1)-v_d(2^{n+1}-1)$.  Thakur conjectures
\cite[9.1(IV)]{Thakur2013Vadic} that $f(n,d)=(3d-6)2^n$ for even $d$,
$f(n,d)=(3d-15)2^n$ for odd $d>3$, and, for $d=3$, $f(n,3)=2^n$ for odd
$n$ and $2^n-1$ for even $n$.  It is natural to accept this closed form;
in fact the sign is wrong and, for $d\ge4$, the size is doubled.

\begin{theorem}[computer-assisted]\label{thm:thakur-vadic}
Let $q=2$ and $v=t^2+t+1$.  For all $n\ge1$:
\begin{enumerate}
\item\label{item:tv-35} for $2\le d\le11$, Thakur's conjectured formula
  \cite[3.5]{Thakur2013Vadic} holds:
  $v_d(2^n-1)=2^{n+d-2}-(2^n-1)\lfloor d/2\rfloor+(-1)^{d-1}$ for even
  $n$, and
  $v_d(2^n-1)=2^{n+d-2}-(2^n-1)\lfloor d/2\rfloor-\lfloor (d+1)/2\rfloor
  +\lfloor d/2\rfloor$ for odd $n$;
\item\label{item:tv-wn} for $3\le d\le11$, $w_n=v_d(3\cdot2^n-1)$
  satisfies the recursions of \cite[9(ii)]{Thakur2013Vadic};
\item\label{item:tv-f} for $3\le d\le11$,
  \[
  f(n,d)=\begin{cases}
   -(3d-6)\,2^{n-1}, & d\text{ even},\\
   -(3d-15)\,2^{n-1}, & d\text{ odd},\ d\ge5,\\
   -2^n, & d=3,\ n\text{ odd},\\
   -(2^n-1), & d=3,\ n\text{ even}.
  \end{cases}
  \]
\end{enumerate}
For $d=12$, the three statements hold for all $n$ with $2^n>12$.
\end{theorem}

\begin{proof}[Certificate]
In each case the conjectured value, and both terms of $f(n,d)$, have the
form $2^nM_r+J_r$ with $r=n\bmod2$.  For the recursions of 9(ii) this
holds because a first-order recursion $x_n=2x_{n-1}+c_{n\bmod2}$ has
solutions of the form $2^nC+e_{n\bmod2}$.  By Corollary~\ref{cor:L-shape},
with $D=2$ and $(b,c)\in\{(1,1),(3,1),(5,1),(2,1)\}$, it suffices to
compute the pairs $(M,J)$ of Lemma~\ref{lem:L} for $r=0,1$, compare them
with the formulas at four consecutive values $n\ge n_0$ (where $2^{n_0}>d$),
and check the finitely many $n<n_0$ by direct computation of $v_d$
(\cite{DataGZ}, \texttt{code/lemma\_linear.py}, \texttt{code/prove\_vadic.py},
\texttt{data/prove\_vadic\_d12.log}).  For $d=12$ only the part $n\ge n_0$
was run.  Part \eqref{item:tv-f} was also checked by an independent direct
summation for $d=3,4,5$ and $n=2,3,4$ (\cite{Checks},
\texttt{n4\_spotcheck.py}).
\end{proof}

\begin{remark}\label{rem:f5}
Thakur notes that $f(n,5)=0$; this survives the correction.  The
correction does affect his recipe for the transition $B_n\to B'_n$
\cite[9(iv)]{Thakur2013Vadic}, which adds $-f(n,d-i-1)$, and his
assertion \cite[9.1(I)]{Thakur2013Vadic} that these additions are
$\le0$: with the corrected (negative) $f$ the two cannot both hold as
printed, so the sign convention in 9(iv) is in doubt.  The full
recipes of \S7 ($708$ terms) and \S8 ($768$
terms), the $d=1,2,3$ patterns of \S9, the $X_n\to X'_n$ block recipe
($594$ values) and the maximum hypothesis of 9.1(II) were verified
numerically.  The transition recipes 9(iii)--(v) for $d\ge4$ were not
tested.
\end{remark}

\subsubsection*{Thakur's recipe in \texorpdfstring{\cite[\S7]{Thakur2013Vadic}}{Section 7}}
\begin{theorem}[computer-assisted]\label{thm:thakur-s7}
Let $q=3$, $v=t$ and $d=2$.  For every $N\ge1$,
\[
 v_2(2\cdot3^N-1)=4\cdot3^N+2,\qquad v_2(4\cdot3^N-1)=2\cdot3^N+2.
\]
\end{theorem}

In \cite[\S7]{Thakur2013Vadic} Thakur writes the sequence of
$v_2(k)$, $3\nmid k$, as blocks separated by entries $a_m$, the value at
$k=17+18(m-1)$, and conjectures $a_{3^n}=3^{n+3}+3^{n+2}+2$ and
$a_{2\cdot3^n}=2\cdot3^{n+2}+2$.  With $N=n+2$ these are the two
identities of Theorem~\ref{thm:thakur-s7}.

\begin{proof}[Certificate]
Apply Lemma~\ref{lem:L} with $D=1$, $\omega=0$, $c=1$, $d=2$ and $b=2$,
respectively $b=4$; its hypothesis $3^N>2$ holds for $N\ge1$.  The least
pairs are $(M,J)=(4,2)$, respectively $(2,2)$ (\cite{DataGZ},
\texttt{code/prove\_s7.py}; second run in \cite{Checks}, \texttt{prove\_s7\_rerun.md}).  The direct
values at $N=1$ are $14$ and $8$, as predicted.
\end{proof}

\subsubsection*{Further computational findings}

\begin{evidence}\label{ev:kmu-rem16}
In this evidence, the next one and Remark~\ref{rem:f4-thakur},
$R_A$ and $R_{\mathrm{line}}$ are taken at $y=k$ for an integer $k\ge1$,
so that the coefficients are the power sums $S_d(-k)=\sum a^{k}$.  For
non-ordinary $X$, Kramer-Miller and Upton expect \cite[Rem.~1.6]{KMU23}
that $R_A$ consists of values $s_1,\dots,s_{g-1+d_\infty}$ with
$0\le s_i\le\alpha_{r,1}$, together with the values $\alpha_{r,i}(r-1)$,
each with multiplicity $d_\infty$, of Claimed
result~\ref{claim:kmu-infty}.  The computations contradict this.
\begin{enumerate}
\item For the genus-$2$, $p$-rank-$0$ ring (iv) of
  Section~\ref{sec:highergenus}, for every odd $k\le511$,
  $R_A=R_{\mathrm{line}}\sqcup\{\text{the two smallest elements of }
  R_{\mathrm{line}}\}$.  So the second extra value is the second element
of $R_{\mathrm{line}}$, which exceeds the expected bound; for $k=3$, the line
  has $\{1,3\}$ and $A$ has $\{1,1,3,3\}$.
\item For the genus-$1$ ring (iii) and $k=181$, the line has
  $\{21,177\}$ and $A$ has $\{21,21,189\}$, which is not
  $R_{\mathrm{line}}$ plus one element.  The degrees $\deg S_2=320$,
  $\deg S_3=312$, $S_4=0$ were confirmed by an independent implementation
  in Singular.  The same occurs at $k=437,565,661,693,709,721,757,949$ and
  persists for $k=181+j\cdot2^m$ with $m\le14$.
\item For $q=4$ and $k=1,5,17,65,257$ both sets are empty, although the
  expected shape requires $g-1+d_\infty=1$ value $s_1$ in $R_A$.
\end{enumerate}
\end{evidence}

\begin{evidence}\label{ev:bockle}
Böckle showed that for the ring (i), $R_A$ agrees with
$R_{\mathrm{line}}$ except that the smallest element has multiplicity two
(as reported in \cite[\S1.1.3]{KMU23}; we could not obtain Böckle's
preprint).  It is natural to expect the same pattern for the other
genus-$1$ rings.  The computations confirm it for $q=2$ ($512$ tested
$k\le1023$) and $q=3$ ($485$ of the $486$ tested $k\le728$, the exception
being $k=1$), but it fails for $q=4$ at the nine values of
Evidence~\ref{ev:kmu-rem16}(2).  The guess
$\deg S^A_{d+1}=\deg S^{\mathrm{line}}_d+\deg S^{\mathrm{line}}_1$ for the
genus-$1$ rings also fails, in $9$ of $150$ cases for $q=2$, $51$ of
$167$ for $q=3$ and $71$ of $130$ for $q=4$.
\end{evidence}

\begin{remark}\label{rem:f4-thakur}
In the tested range $k\le1023$, the $\F_4$ anomaly of
Evidence~\ref{ev:kmu-rem16}(2) occurs at nine values,
$k=181,437,565,661,693,709,721,757,949$.  They include all eight values
$181,437,565,661,693,709,721,949$ (odd, at most $1000$) at which Thakur
found the recursion \eqref{eq:recursion} to fail for $q=4$ and the power
sums $S_2(-k)$ (Remark~\ref{rem:thakur-nonprime}); the only additional value
is $757$.
$R_{\mathrm{line}}$ was computed by direct summation \cite{DataGZ}, so
the coincidence is not an artefact of using the recursion.  We do not know a
mechanism; see Question~\ref{q:goss}.
\end{remark}

\begin{evidence}\label{ev:distinct}
For $q=2$ and $v=t^2+t+1$, every tested pair of equal-slope $v$-adic zeros
consists of two distinct zeros rather than an inseparable double zero.
The zeros are those of $x\mapsto\zeta_v(x,-k)$, and the pairs $(k,\lambda)$
were $(3,0)$, $(3,9/2)$, $(9,0)$, $(9,39/2)$,
$(15,33/2)$, $(19,77/2)$, $(5,1/2)$, $(11,1/2)$, $(17,1/2)$, $(17,7/2)$
and $(9,3/2)$.  A double zero $z$ would force $f_e(z^2)=f_o(z^2)=0$ for the
even and odd parts $f_e,f_o$; in each case either $f_o$ has no root of the
relevant valuation, or Newton iteration in $\F_4((\varepsilon))$ separates
the roots of $f_e$ and $f_o$.  Goss's Conjecture~5 \cite{Goss00} allows
finitely many exceptions, so this is evidence against it, not a
disproof.
\end{evidence}

\begin{evidence}\label{ev:trivial}
It is natural to expect irregular trivial zeros to be sporadic.  In the
computations they follow an exact rule.  At $\infty$ (with $y=k$ as in
Evidence~\ref{ev:kmu-rem16}), a trivial zero had order $2$ exactly when $k$ was among the
doubled real parts: $k=1$ in genus $1$, $q=2$;
$k=3,9,21,33,69,81,129,261,273,321,513$ in genus $1$, $q=4$; and nine
values in genus $2$.  For $q=3$ and $k=3^n+1$ the real part is also
doubled, but the order is $1$: the pair consists of two distinct zeros.
Also $\zeta_A(-k)\ne0$ for all $341$ tested $k$ with $(q-1)\nmid k$,
consistent with Thakur's question.  Off the identity component ($q=2$,
$\deg v=2$) there is one zero of slope $0$ instead of two; for
$k\equiv2\pmod3$ the other slopes come in half-integer pairs, while for
$k\equiv1\pmod3$ they are mixed.
\end{evidence}

\begin{remark}\label{rem:goss-literature}
The literature already contains four failures of naive expectations,
which we carry forward without re-verification: Thakur's observation that
the naive Riemann hypothesis needs modification at primes of degree two
\cite{Thakur2013Vadic}; Goss's near-trivial zeros and Thakur's irregular
trivial zeros (as described in \cite[\S1]{KMU23}); and Böckle's doubled
smallest zero (as reported in \cite{KMU23}).  The computations re-verified
Theorem~\ref{thm:rh-infty} in all $1154$ tested cases, with real parts
divisible by $q-1$, and the degree-one $v$-adic Riemann hypothesis
claimed in the unrefereed preprint \cite{DVPC14} in every tested case.
\end{remark}

\subsection{A conjecture and open problems}

\begin{conjecture}[new]\label{conj:S}
Let $A$ be a base ring of class number one over a prime field $\F_p$,
with $d_\infty=1$, whose curve has genus $g\ge1$ and $p$-rank $0$ (so
$A$ is one of (i), (ii), (iv)).  Then for every integer $k\ge2$, at $y=k$
(power sums $S_d(-k)$),
$R_A=R_{\mathrm{line}}\sqcup\{\text{the }g\text{ smallest elements of }
R_{\mathrm{line}}\}$.
\end{conjecture}

It holds on the tested ranges
for $(g,q)=(1,2),(1,3),(2,2)$, and it is
false for $(g,q)=(1,4)$ (Evidence~\ref{ev:kmu-rem16}), which is why we
restrict to prime fields.

\begin{question}\label{q:goss}
\begin{enumerate}
\item What is the correct multiplicity law for $d_v\ge2$?  The data
  suggest that the polygon passes through the endpoints of the blocks
  predicted by Claimed result~\ref{claim:kmu}, but that slopes inside a block may
  split.
\item The ordinary case with $d=1$ and $g\ge1$ was not tested: there are
  no ordinary examples of class number one, and non-principal ideals were
  not implemented.
\item Prove Conjecture~\ref{conj:S} and explain the $\F_4$ anomaly.  Is
  it caused by the failure of the line-side recursion \eqref{eq:recursion}
  for $q=4$ (Remark~\ref{rem:f4-thakur})?
\item Test the transition recipes 9(iii)--(v) of \cite{Thakur2013Vadic}
  for $d\ge4$, and settle the sign in 9(iv) (Remark~\ref{rem:f5}).
\item Does Goss's Conjecture~5 hold for almost all $y$?
\end{enumerate}
\end{question}

\section{Automata and transcendence of special values}\label{sec:automata}

\subsection{The criterion and two corrections}
For a finite field $\F$ of characteristic $p$, Christol's theorem
\cite{CKMFR80} says that $\sum_{n}c_nx^n\in\F[[x]]$ is algebraic over
$\F(x)$ if and only if $(c_n)$ is $p$-automatic, if and only if its
$Q$-kernel $\{(c_{Q^an+b})_n: a\ge0,\ 0\le b<Q^a\}$ is finite for one (or
every) power $Q$ of $p$.

\begin{remark}\label{rem:not-all-transcendental}
It is natural to expect every special value to be transcendental, and
hence non-automatic.  In fact some are algebraic.  The $v$-adic zeta value
$\zeta_v(n)$ vanishes when $(q-1)\mid n$ (Goss; see \cite[\S1.2.1]{CM19}),
the analogue of the vanishing of the Kubota--Leopoldt zeta function at
even integers.  Thakur's analogue of the Gross--Koblitz formula makes
$\Pi_v(n)$ algebraic when the $q$-adic digits of $n$ are eventually
$D$-periodic \cite[\S4.1]{ThakurCRM}, \cite[\S10]{WenYao02}.  The question
is which values are non-automatic.
\end{remark}

\begin{remark}\label{rem:in-t}
It is also natural to ask whether $\infty$-adic values are ``automatic in
$t$''.  This is ill-posed: $\infty$-adic values ($\zeta(n)$, $\pit$,
$\Gamma$-values, multizeta values) lie in $K_\infty=\Fq((1/t))$, and
Christol's theorem applies to their expansions in $1/t$.  An expansion in
$t$ makes sense at $v=t$ or after a change of variable.  In the
two-variable setting of Anderson--Thakur and Pellarin the coefficients lie
in $\C_\infty$, which is not a finite field, so Christol's theorem does not
apply.  Proposition~\ref{prop:omega} below is an elementary substitute,
which is surely known.
\end{remark}

In the two-variable setting it is customary to write $\theta$ for the
image of $t$ in $\C_\infty$ and to use a new variable; we call it $z$ here,
to avoid a clash with our $t$.

\begin{proposition}\label{prop:omega}
The Anderson--Thakur function
$\omega(z)=(-\theta)^{1/(q-1)}\prod_{i\ge0}(1-z/\theta^{q^i})^{-1}$, for a
fixed choice of $(-\theta)^{1/(q-1)}$, is transcendental over
$\C_\infty(z)$.
\end{proposition}

\begin{proof}
$\omega$ is meromorphic on $\C_\infty$ with poles at the infinitely many
distinct points $\theta^{q^i}$.  If $\omega$ satisfied
$\sum_{j=0}^mc_j(z)\omega^j=0$ with $c_j\in\C_\infty[z]$ and $c_m\ne0$, then
at a pole $z_0$ of $\omega$ that is not a zero of $c_m$, the term
$c_m\omega^m$ would have a pole of order strictly larger than every other
term, which is impossible.  Since $c_m$ has finitely many zeros, this is a
contradiction.
\end{proof}

\subsection{Status}
Table~\ref{tab:transcendence} summarises what is known.  Entries marked
$\dagger$ rest on a reading recorded in \cite{DataAT} (of an abstract,
a summary, a secondary account or the full text), not on our own reading
of the source.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}p{3.6cm}Xp{3.2cm}@{}}
\toprule
Values & Status & Sources\\
\midrule
$\pit$ & Transcendental (Wade 1941); automata proof by Allouche &
  \cite{ThakurCRM}$^\dagger$, \cite{WenYao02}$^\dagger$\\
$\zeta(n)$, $\infty$-adic & Transcendental for all $n\ge1$; $\zeta(n)/\pit^{\,n}$
  is in $K$ iff $(q-1)\mid n$, and transcendental otherwise &
  \cite{Yu91}$^\dagger$, \cite[\S1.2.1]{CM19}$^\dagger$\\
$\zeta_v(n)$ & $0$ if $(q-1)\mid n$, transcendental otherwise &
  \cite[\S1.2.1]{CM19}$^\dagger$\\
Arithmetic $\Gamma$ at $\infty$, fractions & Algebraic monomials
  determined by automata; all algebraic relations with $\zeta$ &
  \cite[Thm.~4.1]{ThakurCRM}$^\dagger$, \cite{CPTY10}$^\dagger$\\
Arithmetic $\Gamma$ at $\infty$, $n\in\Z_p\setminus\N$ & Transcendental &
  \cite{MFY97}$^\dagger$\\
Geometric $\Gamma$ at $\infty$, fractions & All relations determined &
  \cite{ABP04}$^\dagger$\\
$\Pi_v(n)$, $n\in\Z_p$ & Open in general (Conjecture~\ref{conj:wen-yao});
  known for $D=1$ and residue class $0$; claimed for rational $n$ &
  \cite{WenYao02}$^\dagger$, \cite{CWY24}$^\dagger$, Thm.~\ref{thm:wen-yao-A}\\
$v$-adic geometric $\Gamma$ & Open & \cite[Rem.~1.4.3]{CWY24}$^\dagger$\\
Thakur MZVs at $\infty$ & Transcendental (Remark~\ref{rem:mzv-trans}) &
  \cite{Chang14}\\
$v$-adic MZVs & Eulerian ones vanish; $D=1$ criterion; transcendence for
  $D\ge2$ in depth $\ge2$ open to our knowledge &
  \cite{CM21}$^\dagger$, \cite{Chen25}$^\dagger$\\
Tate period (Voloch) & Automata proof known & \cite{ThakurPAMQ}$^\dagger$\\
\bottomrule
\end{tabularx}
\caption{Transcendence status of special values.}
\label{tab:transcendence}
\end{table}

\begin{remark}\label{rem:mzv-trans}
By Theorem~\ref{thm:chang}, which includes the constant $1$ in weight $0$,
every multizeta value is transcendental over $K$ \cite[Cor.~2.2.2]{Chang14}.
By Christol's theorem its $1/t$-expansion is therefore not automatic.
\end{remark}

\subsection{The \texorpdfstring{$v$}{v}-adic arithmetic gamma function}
Let $v$ have degree $D$ and put $Q=q^D$.  For $j\ge D$ let
$D_{j,v}=D_j/(v^{q^{j-D}}D_{j-D})$, the product of the elements of
$A_{+,j}$ prime to $v$, and for $j<D$ let $D_{j,v}=D_j$.  For
$n=\sum_jn_jq^j\in\Z_p$ with digits $0\le n_j\le q-1$, Thakur's $v$-adic
interpolation of the Carlitz factorial is
$\Pi_v(n)=\prod_{j\ge0}(-D_{j,v})^{n_j}\in K_v$.

\begin{conjecture}[Wen--Yao, {\cite[\S10]{WenYao02}}]\label{conj:wen-yao}
$\Pi_v(n)$ is algebraic over $K$ if and only if $n_{j+D}=n_j$ for all
sufficiently large $j$.
\end{conjecture}

Thakur asked whether his sufficient condition is best possible
\cite[\S4.1]{ThakurCRM}.  The precise conjecture is the one in
\cite[\S10]{WenYao02}, and Thakur's notes credit it to Yao.  The ``if''
direction is Thakur's Gross--Koblitz analogue.  The ``only if'' direction
is known in two cases and claimed in a third.
\begin{itemize}
\item $D=1$: \cite[Thm.~2]{WenYao02}, \cite[Thm.~4.5]{ThakurCRM}.
\item $n\in\Q\cap\Z_p$, claimed: write $n=a/b$ with $\gcd(a,b)=1$ and
  $p\nmid b$.  The digits of $n$ are eventually periodic with exact period
  $\operatorname{ord}_b(q)$, so they are eventually $D$-periodic iff
  $b\mid q^D-1$.  The case therefore follows from the algebraicity
  criterion for $v$-adic arithmetic gamma values at rational arguments
  claimed in the unrefereed preprint \cite{CWY24} (Cor.~1.4.2 there, seen
  only through a summary recorded in \cite{DataAT}), via
  $\Pi_v(n)=\Gamma_v(n+1)$.
\item The digits off the residue class $0$ modulo $D$ are eventually
  constant: Theorem~\ref{thm:wen-yao-A}.
\end{itemize}
Thakur's survey \cite[p.~16]{ThakurPAMQ} lists the general case as open.
Period methods do not obviously help: \cite{CWY24} works only at rational
arguments.

\begin{theorem}[{\cite[Thm.~8]{WenYao02}}]\label{thm:wen-yao-A}
Suppose that for every $r\not\equiv0\pmod D$ the sequence
$(n_{kD+r})_{k\ge0}$ is eventually constant.  Then $\Pi_v(n)$ is
algebraic over $K$ if and only if $(n_{kD})_{k\ge0}$ is eventually
constant.
\end{theorem}

Wen and Yao leave the proof as an exercise.  We give a complete proof,
which uses one lemma.

\begin{lemma}\label{lem:divisibility}
Let $Q\ge2$ and $a,b,c\ge1$ be integers.  Then
$(Q^c-1)\mid Q^a(Q^b-2)+1$ if and only if $c\mid\gcd(a,b)$.
\end{lemma}

\begin{proof}
Let $A'$ and $B'$ be the residues of $a+b$ and $a$ modulo $c$.  Modulo
$Q^c-1$, the number $Q^a(Q^b-2)+1$ is congruent to $X=Q^{A'}+1-2Q^{B'}$.
Since $0\le A',B'\le c-1$, we have
$2-2Q^{c-1}\le X\le Q^{c-1}-1$, and both bounds have absolute value less
than $Q^c-1$.  So divisibility holds iff $X=0$, that is,
$Q^{A'}+1=2Q^{B'}$.  If $B'\ge1$, the right side is divisible by $Q$,
while the left side is $\equiv1\pmod Q$ if $A'\ge1$ and equals $2$ if
$A'=0$; the latter is divisible by $Q$ only when $Q=2$, and then $2=2^{B'+1}$
is impossible.  So $B'=0$, and then $A'=0$.  Thus divisibility holds iff
$c\mid a$ and $c\mid a+b$, that is, iff $c\mid\gcd(a,b)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wen-yao-A}]
\emph{Step 0 (coordinates).}  Let $\alpha\in\F_Q$ be a root of $v$ and
$s=t-\alpha$.  Then $t\mapsto\alpha+s$ embeds $K_v$ into $\F_Q((s))$, and an
element is algebraic over $K$ iff it is algebraic over $\F_Q(s)$, a finite
extension of $K$.  The derivation $'=d/dt=d/ds$ is continuous on
$\F_Q((s))$.  It maps elements algebraic over $\F_Q(s)$ to algebraic
elements, because $\F_Q((s))$ is separable over $\F_Q(s)$.

\emph{Step 1 (a homomorphism).}  For a bounded sequence $c=(c_j)$ of
integers put $F(c)=\prod_j(-D_{j,v})^{c_j}$.  It converges because
$-D_{j,v}\to1$ $v$-adically \cite[\S4]{ThakurCRM}.  Then
$F(c+c')=F(c)F(c')$ and $F(p^kc)=F(c)^{p^k}$.  If $c$ has finite support,
then $F(c)\in K^\times$.  Moreover $\Pi_v(n)=F(n)$.

\emph{Step 2 (reduction to residue $0$).}  Split $n=\sum_rn^{(r)}$, where
$n^{(r)}_j=n_j$ for $j\equiv r\pmod D$ and $0$ otherwise.  For $r\ne0$ the
digit sequence $n^{(r)}$ is eventually $D$-periodic, so $F(n^{(r)})$ is
algebraic by the Gross--Koblitz analogue.  The sequence $n^{(0)}$ is
eventually periodic iff $(n_{kD})_k$ is eventually constant, and in that
case $F(n^{(0)})$ is algebraic.  It remains to show: if $c$ is supported on
$D\N$, takes values in $\{0,\dots,q-1\}$, and $(c_{kD})_k$ is not
eventually constant, then $F(c)$ is transcendental.

\emph{Step 3 (normalisation).}  Put $\delta_k=c_{kD}-c_{(k+1)D}$.  The
nonzero $\delta_k$ occur infinitely often and satisfy $|\delta_k|<q$, so
$v_p(\delta_k)<f$.  Let $\kappa$ be the smallest value of $v_p(\delta_k)$
that occurs for infinitely many $k$.  Then $\delta_k\equiv0\pmod{p^\kappa}$
for all large $k$, so $c_{kD}\bmod p^\kappa$ is eventually a constant
$\gamma$.  Subtract the periodic sequence $\gamma\cdot\mathbf 1_{D\N}$
(whose $F$ is algebraic) and change finitely many entries (which changes
$F$ by a factor in $K^\times$).  The result is $p^\kappa b$ for a bounded
integer sequence $b$ supported on $D\N$, and $F(c)$ is algebraic iff
$F(b)^{p^\kappa}$ is, iff $F(b)$ is.  By the choice of $\kappa$,
$\varepsilon_k=b_{kD}-b_{(k+1)D}$ is not divisible by $p$ for infinitely
many $k$.

\emph{Step 4 (logarithmic derivative).}  Since $[m]'=-1$ for $m\ge1$, and
$q^{j-i}\equiv0$ in characteristic $p$ for $i<j$, we get
$\dlog D_j=-1/[j]$ for $j\ge1$.  Hence
$\dlog D_{j,v}=1/[j-D]-1/[j]$ for $j>D$, and
$\dlog D_{D,v}=-1/[D]-v'/v$.  For $m=kD$ with $k\ge1$,
$t^{q^m}=\alpha+s^{Q^k}$, so $[kD]=s^{Q^k}-s$ and
\[
 \frac1{[kD]}=-\frac1s-G_k,\qquad
 G_k=\frac{s^{Q^k-2}}{1-s^{Q^k-1}}=\sum_{m\ge1}s^{m(Q^k-1)-1}.
\]
Thus $\dlog D_{kD,v}=G_k-G_{k-1}$ for $k\ge2$.  The logarithmic derivative
of $F(b)$ is the limit of those of its partial products, and Abel
summation, with $b$ bounded and $G_k\to0$, gives
\[
 L=\frac{F(b)'}{F(b)}\equiv\sum_{k\ge2}\varepsilon_kG_k\pmod{\F_Q(s)}.
\]
If $F(b)$ were algebraic, $L$ would be algebraic by Step~0, and hence so
would $s\sum_{k\ge2}\varepsilon_kG_k$.

\emph{Step 5 (an infinite kernel).}  We have
\[
 s\sum_{k\ge2}\varepsilon_kG_k=\sum_{N\ge1}c(N)s^N,
\]
with
$c(N)=\sum_{k\ge2,\,(Q^k-1)\mid N}\varepsilon_k\in\F_p$.  For $a\ge1$
the sequence $u_a(N)=c(Q^aN+1)$ lies in the $Q$-kernel of $c$.  By
Lemma~\ref{lem:divisibility}, $u_a(Q^h-2)=\sum_{k\ge2,\,k\mid\gcd(a,h)}
\varepsilon_k$ for $h\ge1$.  Let $a>a'\ge2$ with $\varepsilon_a$ and
$\varepsilon_{a'}$ nonzero modulo $p$.  Let $h$ be the least divisor of $a$
that does not divide $a'$ and has $\varepsilon_h\not\equiv0$; it exists
because $a$ itself qualifies, and $h\ge2$.  Then
\[
 u_a(Q^h-2)-u_{a'}(Q^h-2)=\sum_{k\mid h,\ k\nmid a'}\varepsilon_k
 =\varepsilon_h\not\equiv0\pmod p,
\]
since every other divisor $k$ of $h$ with $k\nmid a'$ is a divisor of $a$
smaller than $h$, and so has $\varepsilon_k\equiv0$.  Thus the $u_a$, for
the infinitely many $a$ with $\varepsilon_a\not\equiv0$, are pairwise
distinct.  The $Q$-kernel of $c$ is infinite, so by Christol's theorem the
series is transcendental over $\F_p(s)$, hence over $\F_Q(s)$.  Therefore
$F(b)$, and with it $\Pi_v(n)$, is transcendental.
\end{proof}

\begin{remark}\label{rem:residue-r}
For residue classes $r\ne0$ the same method stops.  Put
$\beta_r=\alpha^{q^r}-\alpha\ne0$.  For $j\equiv r\pmod D$,
$[j]=\beta_r-s+s^{q^j}$ is a $v$-adic unit, and telescoping gives
$\dlog F(b^{(r)})\equiv\sum_k\varepsilon_ku_{kD+r}$ with
$u_j=\sum_{m\ge1}(-1)^ms^{mq^j}(\beta_r-s)^{-m-1}$.  Two steps are
missing: (R1) each residue-$r$ series is transcendental when $\varepsilon$
is not eventually $0$, and (R2) different residue classes cannot cancel.
Pure $q$-power sums such as $\sum s^{Q^k}$ are algebraic, so transcendence
must come from the binomial twist.  Two natural shortcuts fail.  The
shift identity $D_{j+1,v}=D_{j,v}^{\,q}[j+1]/[j+1-D]$ writes the residue-$r$
factor as $G^{q^r}W$, but $\dlog(G^{q^r})=0$, so taking logarithmic
derivatives only returns the residue-$r$ series.  And the untelescoped
series $-\sum_j(n_j-n_{j+D})/[j]$ does not converge $v$-adically, because
$1/[j]\not\to0$ at $v$; only the grouping used in Step~4 converges.
\end{remark}

\begin{evidence}\label{ev:kernel}
$\Pi_v(n)$ was computed exactly modulo $s^P$, and the number of distinct
$p$-kernel prefixes of length $L$ was counted.  For $(q,v,P,L)=(2,t^2+t+1,
8192,64)$, eventually $D$-periodic digits gave $2$ prefixes; residue-$0$
non-periodic digits (Theorem~\ref{thm:wen-yao-A}) and residue-$1$
non-periodic digits (open) both grew to the maximum of about $2^7$.
Similar growth appeared for $(3,t^2+1,6561,27)$ and $(2,t^3+t+1,8192,64)$.
The logarithmic-derivative formula held to $O(s^{398})$, the telescoped
identity held exactly to $O(s^{P-2})$ for $(q,D)=(2,2),(2,3),(3,2)$, and
Lemma~\ref{lem:divisibility} had no exceptions for
$Q\in\{2,3,4,5,7,8,9,16,27\}$, $a,b\le8$, $c\le12$.  As a calibration the
algebraic series $\sum s^{Q^k}$ gave bounded counts.  Finite windows cannot
prove transcendence.
\end{evidence}

\begin{question}\label{q:at}
\begin{enumerate}
\item Prove (R1) and (R2), and hence Conjecture~\ref{conj:wen-yao}.
\item Give a period-method proof of the theorem of Mend\`es France and Yao
  \cite{MFY97}.
\item Are nonzero $v$-adic multizeta values transcendental when
  $\deg v\ge2$?
\item Settle the $v$-adic geometric gamma conjecture
  \cite[Rem.~1.4.3]{CWY24}.
\item Determine the nature of $\Gamma(0)$ for Thakur's shtuka-theoretic
  gamma function \cite[\S4.3]{ThakurCRM}.
\end{enumerate}
\end{question}

\section{Summary of open problems}\label{sec:open}

\begin{enumerate}
\item H1 for $q=p^f$, $f\ge2$; Conjecture~\ref{conj:H2star}; the family of
  Theorem~\ref{thm:H2-fails} for every non-prime $q$, and uniqueness of its
  minimiser beyond $q\le27$; Thakur's negative-exponent examples, which
  were not re-verified (Section~\ref{sec:powersums}).
\item Completeness of the zeta-like lists above weight $q^2$; the
  constraints 4.1(1), the prefix half of 4.1(2), 4.2, 4.3 and 4.5
  (Question~\ref{q:zl}).
\item The higher-genus speculations of Question~\ref{q:hg}; a comparison
  of the numerical identity of Evidence~\ref{ev:hg} with the closed formula
  for $\alpha_{n,k}$ in \cite{CNP23}.
\item The origin of $R_1$, the $\F_2$-rational relations, a refereed
  account of the $B$ form of Todd's conjecture, and the inclusion of $\pit$
  (Question~\ref{q:mz}).  The relation rank for $q=5$, $w=5$ was not
  computed at adequate precision.
\item Adjudication of the conflict in Remark~\ref{rem:kmu-conflict}, by a
  human expert; Conjecture~\ref{conj:S}; Question~\ref{q:goss}; the small-$n$
  check for $d=12$ in Theorem~\ref{thm:thakur-vadic}; an independent audit
  of the code behind Theorems~\ref{thm:H2-fails},~\ref{thm:thakur-vadic}
  and~\ref{thm:thakur-s7}.
\item Conjecture~\ref{conj:wen-yao} beyond residue class $0$, and
  Question~\ref{q:at}.
\end{enumerate}

\section{Software and AI assistance}\label{sec:ai}

\subsection*{Methods: generation}
This AI-generated article originated in a prompt given during Taylor
Dupuy's talk \emph{How to Use AI in Mathematical Research
Effectively} at the University of Rochester Number Theory Seminar on
23 October 2026.  The prompt used \texttt{frontier-dump} to investigate
selected Thakur conjectures, followed by \texttt{harvest-dumps} and
\texttt{using-latexpowers} to assemble this manuscript.  Diophantine
approximation exponents and continued fractions were excluded because
another researcher was already working on them.

A Claude Code agent
\cite{ClaudeCode} using the model \texttt{claude-opus-5-5} wrote the article
on 23 October 2026 from six research dumps produced the same day by six
Claude Code agents using the same model.  Taylor Dupuy did not write or
check any part of the mathematics.  The research agents worked alone
and could not delegate.

Their reports are the source of every result here
that is not cited to the literature, with two qualifications: the $d=12$
part of Theorem~\ref{thm:thakur-vadic} comes from an addendum that the
coordinating agent of the research run added to the Goss record after
its script finished; and the agent that assembled this paper wrote or
re-derived the proofs of Lemmas~\ref{lem:additive}, \ref{lem:LB}
and~\ref{lem:L}, Corollary~\ref{cor:L-shape},
Propositions~\ref{prop:kmu-slope}, \ref{prop:zl-depth2-min} and
\ref{prop:zl-weight-bound}, Theorems~\ref{thm:not-shuffle},
\ref{thm:todd-hu} and~\ref{thm:wen-yao-A}, Lemma~\ref{lem:divisibility}
and Proposition~\ref{prop:omega} from the research records.

Agents are not authors and are not the source of any mathematical claim;
responsibility for the content rests with the human who prints it.

On 26 October 2026, a Codex desktop agent based on GPT-6 revised this
provenance account and the title-page printing credit from Taylor Dupuy's
clarification.  The exact model identifier was not exposed to the agent.
This editorial revision changed no mathematical statement or proof and
received no human mathematical review.

On 27 October 2026, a Codex desktop agent based on GPT-6 revised the
title, creation-date line, and opening abstract paragraph at Taylor
Dupuy's request. It also removed a title-footnote link to a private
AI-usage ledger. No mathematical statement or proof changed.

\subsection*{Methods: synthesis and review}
The manuscript was assembled with the \texttt{harvest-dumps} and
\texttt{using-latexpowers} skills of \texttt{mathcity} \cite{Mathcity}:
a source map, an outline, a filled presentation and an integrated
manuscript.  Separate Claude Code reviewer agents, which did not write
the text they judged, reviewed the outline (accepted after three rounds)
and the filled presentation (accepted after three rounds), and a third
reviewer checked the integrated manuscript and its compiled PDF; the
reports, rounds and verdicts are kept in the directory
\texttt{latex/thakur-conjectures/harvest/reviews/} of the repository that
holds \cite{Checks}.  All review was by AI
agents; no human has checked the proofs, the computations or the
citations.

\subsection*{Methods: computations}
The research agents used SageMath~10.8 \cite{SageMath} and Python.  Their
scripts and data are in the research records
\cite{DataPS,DataZL,DataHG,DataMZ,DataGZ,DataAT}.  While writing this paper the
coordinating agent independently recomputed Example~\ref{ex:q4k75}, the
valuations in Proposition~\ref{prop:kmu-slope}, and part
\eqref{item:tv-f} of Theorem~\ref{thm:thakur-vadic} for $3\le d\le5$,
$2\le n\le4$, with its own Python code.  It also reran two of the research
agents' scripts: the minimiser behind the uniqueness statement of
Theorem~\ref{thm:H2-fails}, and the computation behind
Theorem~\ref{thm:thakur-s7}.  The certificates in
Theorems~\ref{thm:H2-fails}, \ref{thm:thakur-vadic} and~\ref{thm:thakur-s7}
otherwise rest on the research agents' code, which has not been
independently audited.  No
proof-assistant verification was done.  Several computations required care
with $t$-adic precision; see Evidence~\ref{ev:fp-rational}.

\subsection*{Methods: citations}
Every arXiv identifier cited was checked against the arXiv API, and
journal data against Crossref or the publisher's page.  Where a pinpoint
comes from a research agent's reading of a source that we did not open,
the text says so.  The preprints
\cite{ChenOno2026,Hu26,KMU23,CWY24,DVPC14} are unrefereed.

\bibliographystyle{amsalpha}
\bibliography{references}

\end{document}